\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage[left=30mm,right=30mm,top=29mm,bottom=28mm,headheight=15pt,headsep=10mm]{geometry}
\usepackage[unicode,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{RGB}{19,45,62}
\definecolor{teal}{RGB}{0,89,95}
\definecolor{muted}{RGB}{63,79,86}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={A sharp lower bound for bipartite distinct distances in the plane},
 pdfauthor={longjia Xue},pdfsubject={Erdos problem 661. Generated with AI assistance. The full mathematical proof has been formalized in Lean 4. Not peer reviewed.},
 pdfkeywords={bipartite distinct distances, Erdos 661, Lean, arithmetic sieve}}
\fancypagestyle{opening}{\fancyhf{}
\fancyfoot[L]{\footnotesize\color{muted}30 December 2026\quad $\cdot$\quad Version 2}
\fancyfoot[R]{\small\color{ink}\thepage}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{inputthm}[theorem]{Formal lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\NN}{\mathbb N}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\ee}{\mathrm e}
\newcommand{\eps}{\varepsilon}
\newcommand{\Del}{\Delta}
\newcommand{\dx}{\mathcal D}
\newcommand{\BiggB}{\mathcal B}
\newcommand{\BX}{\operatorname{Box}}
\newcommand{\Adm}{\operatorname{Adm}}
\newcommand{\Cst}{\mathcal K}

\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Norm}{\operatorname{N}}
\newcommand{\frp}{\mathfrak p}
\newcommand{\frI}{\mathfrak a}

\newcommand{\cS}{\mathcal S}

\newcommand{\Lean}[1]{\text{\small\ttfamily\detokenize{#1}}}
\newcommand{\loc}[2]{\textcolor{teal}{\Lean{#1}\,\textup{\footnotesize(#2)}}}
\newcommand{\cert}[1]{\par\nopagebreak[3]\smallskip\begingroup\raggedright
\noindent{\footnotesize\sffamily\color{teal}LEAN}\enskip{\small #1}\par\endgroup\smallskip}
\newcommand{\casehead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}

\begin{document}
\thispagestyle{opening}
\begin{center}
{\small\sffamily\color{teal} DISCRETE GEOMETRY\quad / \quad ERD\H OS PROBLEM 661}\\[14pt]
{\LARGE\bfseries\color{ink}A sharp lower bound for bipartite\\[4pt]
distinct distances in the plane\par}
\vspace{12pt}
{\large longjia Xue}\par
\vspace{6pt}
{\small\sffamily\color{muted}Generated with AI assistance\enspace $\cdot$ \enspace Not peer reviewed\par}
\vspace{3pt}
{\normalsize\bfseries\color{teal}The full mathematical proof has been formalized in Lean~4.\par}
\end{center}
\begin{abstract}
Let $A$ and $B$ be disjoint sets of $n$ points each in the Euclidean
plane. We give an unconditional Lean~4 proof that the distances
between the sets take at least $c n/\sqrt{\log n}$ distinct values
for all sufficiently large $n$, with an absolute constant $c>0$.
This gives a negative answer to Erd\H os problem~661 and matches
the square-grid upper bound. We adapt Price's arithmetic method
to the bipartite setting. Common neighbours recover additive
information about the union from displacements between the colours.
Two adjacent centres place substantial subsets of both colours
in a single arithmetic box. We then shrink the box while controlling
the loss in each colour. At the last scale we apply a sieve and
a comparison count to pairs of opposite colours.
\end{abstract}
\noindent{\small \textit{Keywords.} Distinct distances, bipartite point sets, additive structure,
number fields, sieve methods, formal verification.}
\section{The problem and the result}\label{sec:intro}

For finite subsets of the plane put
\[
 \dx(A,B)=\{\lVert a-b\rVert_2:a\in A,\ b\in B\},
 \qquad \Del(A,B)=|\dx(A,B)|.
\]
Let $m(n)$ be the least possible value of $\Del(A,B)$ for disjoint
$A,B$ of cardinality $n$. We use the formulation of Erd\H os
problem~661 in the \emph{Formal Conjectures} project and in the
Goldbach problem registry \cite{FC,GB}. It asks whether
\begin{equation}\label{eq:question}
 m(n)=o\!\left(\frac n{\sqrt{\log n}}\right).
\end{equation}
The two sets are required to be disjoint even at a single point.
All logarithms in the paper are natural.

\begin{theorem}\label{th:main}
There are absolute constants $c>0$ and $n_0$ such that, for every
$n\ge n_0$ and every pair of disjoint $n$-point sets $A,B\subset\RR^2$,
\[
                 \Del(A,B)> c\,\frac{n}{\sqrt{\log n}}.
\]
In particular, \eqref{eq:question} is false.
\end{theorem}

\begin{cor}\label{cor:order}
As $n\to\infty$, one has $m(n)\asymp n/\sqrt{\log n}$.
\end{cor}
\begin{proof}
For the upper bound let $h=\lfloor\sqrt{2n}\rfloor$ and partition
any $2n$ points of $\{0,\ldots,h\}^2$ into two sets of $n$.
Every squared cross-distance is a positive sum of two integer
squares and is at most $2h^2\le 4n$. The two-squares estimate
\cite[eq.~(1.2)]{BM} bounds their number by $O(n/\sqrt{\log n})$.
The lower bound is Theorem~\ref{th:main}.
\end{proof}

\subsection{Previous work and formal contribution}
The classical distinct distances problem of Erd\H os \cite{Erdos}
concerns \emph{all} pairs of a point set. Elekes and Sharir \cite{ES}
related equal-length pairs to rigid motions. Guth and Katz \cite{GK}
used this approach to prove a lower bound of order $N/\log N$ for
a set of $N$ points. In the bipartite setting Mathialagan
\cite{Mathialagan} obtained, in particular, the bound
$\Omega(n/\log n)$ for equal sizes. Price's preprint \cite{Price}
gives an arithmetic approach at the scale $N/\sqrt{\log N}$ for
the all-pairs problem. We use the version of its formal development
adapted to Lean~4.36 in \cite{GB,PriceLean}.

Hasegawa~\cite{Hasegawa} and Alc\'antara~\cite{Alcantara}
previously proposed negative answers to Erd\H os problem~661.
Both preprints give the lower bound at the scale in
Theorem~\ref{th:main}. Hasegawa's accompanying Lean development
proves the grid upper bound and a balanced splitting inequality
unconditionally. Its theorem \Lean{negativeAnswer} for the planar
question assumes three inputs, called \Lean{HistoryInput},
\Lean{HighMultiplicity} and \Lean{GeometryInput}
in \Lean{HeightBridge.lean}.

Our proof adapts Price's method and shares two steps with
Alc\'antara's preprint~\cite[Sections~6 and~7.2]{Alcantara}.
The two-star construction places both colours in a common box
by choosing adjacent centres (Lemma~\ref{lem:stars}). The
mixed-difference argument represents a difference between
opposite colours by two same-colour differences and the
displacement of a third edge. Counting the choices of this edge
cancels the sieve density in~\eqref{eq:bridge}. Figure~\ref{fig:paths}
illustrates both steps.

\paragraph{Formal contribution.}
To the best of our knowledge, this is the first publicly available
unconditional Lean~4 proof of the negation of the main statement
of Erd\H os problem~661 in \emph{Formal Conjectures}~\cite{FC}.
The Goldbach repository contains the complete proof~\cite{Public661}.
The priority claim concerns the formal proof alone.
Section~\ref{sec:formal} identifies the exact statement and
explains how the proof discharges all mathematical hypotheses.

\subsection{What changes when only cross-distances count?}
There is a direction issue in using an all-pairs bound.
If $P=A\sqcup B$, then the positive distance set of $P$ contains
$\dx(A,B)$. A lower bound for the containing set says nothing by
itself about which distances occur across the cut. The issue
persists inside a small region or an arithmetic progression.
For instance, obtaining a highly structured large subset of $P$
does not by itself ensure that the subset meets both colours.

The main distinction in the proof is between the objects furnishing
a lower bound and those used to estimate an error from above. We
pigeonhole lengths and count surviving edges in $A\times B$,
occasionally using both orientations for displacements. We may
bound a nonnegative error by counting more pairs in $P\times P$.
We keep track of these two directions explicitly.

\subsection{Outline and scope}
Identify the plane isometrically with $\CC$. A small number of
cross-distances has three consequences. First, the points have an
algebraic model of controlled degree. A count of displacement vectors,
followed by an argument with common neighbours, gives a large set
with small difference set. Second, arithmetic restrictions on
equal-length comparisons produce many links from one colour to the
other. Two adjacent stars of links give one box for both colours.
The same construction with much smaller loss reduces the scale
of an existing box. Third, once the scale is bounded, a sieve on
one member of each pair of conjugate prime ideals yields the required
count on a cross rectangle.

Figure~\ref{fig:paths} illustrates three uses of two colours.
In the first and last, many choices of an intermediate point or a
bridge edge represent the same difference. In the middle, it is
the existence of one adjacent pair of centres that matters.
\begin{figure}[htbp]
\centering
\begingroup
\setlength{\unitlength}{1pt}
\newcommand{\dotA}[2]{\put(#1,#2){\color{teal}\circle*{5.6}}}
\newcommand{\dotB}[2]{\put(#1,#2){\makebox(0,0){\color{ink}\rule{5.1pt}{5.1pt}}}}
\newcommand{\symbolAt}[3]{\put(#1,#2){\makebox(0,0){$#3$}}}
\small
\begin{picture}(384,96)
\color{ink}
\linethickness{0.65pt}
\put(29,75){\vector(2,-1){48}}
\put(29,21){\vector(2,1){48}}
\dotA{26}{76.5}\dotA{26}{19.5}\dotB{83}{48}
\symbolAt{16}{76.5}{x}\symbolAt{16}{19.5}{y}\symbolAt{94}{48}{z}
\symbolAt{56}{73}{z-x}\symbolAt{56}{22}{z-y}
\put(57,2){\makebox(0,0){\footnotesize (a) Common target}}
\color{muted}
\put(162,76){\line(2,-1){56}}\put(162,20){\line(2,1){56}}
\put(162,48){\line(2,-1){56}}\put(162,48){\line(2,1){56}}
\linethickness{1.5pt}
\color{teal}\put(162,48){\line(1,0){56}}
\dotA{162}{48}\dotB{218}{48}\dotA{162}{76}\dotA{162}{20}
\dotB{218}{76}\dotB{218}{20}
\color{ink}
\symbolAt{151}{48}{x}\symbolAt{229}{48}{y}
\symbolAt{151}{76}{q}\symbolAt{229}{76}{r}
\put(190,2){\makebox(0,0){\footnotesize (b) Adjacent centres}}
\linethickness{0.65pt}
\put(294,24){\vector(0,1){44}}\put(350,70){\vector(0,-1){44}}
\color{teal}\linethickness{1.1pt}\put(300,74){\vector(1,0){44}}
\dotA{294}{20}\dotA{294}{74}\dotB{350}{74}\dotB{350}{20}
\color{ink}
\symbolAt{283}{20}{a}\symbolAt{283}{74}{x}
\symbolAt{361}{20}{b}\symbolAt{361}{74}{y}
\symbolAt{322}{86}{y-x}\symbolAt{322}{45}{b-a}
\put(322,2){\makebox(0,0){\footnotesize (c) A mixed difference}}
\end{picture}
\endgroup
\caption{Circles and squares distinguish the two sets. In (a)
subtract the two arrows. In (b) use the link $xy$ to express the
points $q,r$ relative to $x$. In (c) sum the arrows along the
path from $a$ to $b$. See Lemmas~\ref{lem:common},
\ref{lem:stars} and equation~\eqref{eq:bridge}.}
\label{fig:paths}
\end{figure}

We give the numerical reduction first. This makes precise how much
uniformity each estimate must supply. Sections~\ref{sec:comp}--\ref{sec:end}
prove the three ingredients. Some of the algebraic and sieve estimates
are long finite arguments. We state the forms we use as \emph{formal
lemmas}, explain their construction, and supply their proofs in the
accompanying Lean sources. These proofs are part of this paper's
mathematical argument. A source locator gives a module name and line
numbers in that exact version. The dependency table in the supplement
also distinguishes new modules from the 99 imported modules for
problem~89. No unproved form of the all-pairs conjecture is assumed.
The Lean proof of Corollary~\ref{cor:order} combines our lower bound
with an adaptation of Hasegawa's unconditional proof of the grid
upper bound~\cite{Hasegawa}. It also proves the required
two-squares estimate.

\section{Arithmetic boxes and the reduction}\label{sec:reduction}
For a disjoint union $P=A\sqcup B$ let
\[
 N=|P|,\quad L(N)=\log(2N),\quad W(N)=\log L(N),\quad
 \Cst(A,B)=\Del(A,B)\sqrt{L(N)} .
\]
Call the pair \emph{balanced} if $|A|=|B|$. In particular $N$ is
the total population, and $n$ in Theorem~\ref{th:main} is the size
of one colour. If $Q\subseteq A$, $R\subseteq B$ and $|Q\cup R|\ge2$,
then
\begin{equation}\label{eq:mono}
                   \Cst(Q,R)\le\Cst(A,B).
\end{equation}
Indeed both factors are monotone. A simultaneous similarity
$z\mapsto uz+v$, $u\ne0$, leaves the number of different lengths
unchanged. This assertion would fail for two independently chosen
similarities.

\begin{definition}\label{def:box}
Write $\BX(P;H,D)$ if there exist a number field $F\subset\CC$ stable
under complex conjugation, a map $f(z)=uz+v$ with $u\ne0$ and
$f(P)\subset F$, a nonzero fractional ideal $\frI$ of $\OO_F$,
and positive radii $R_\sigma$ indexed by the $d=[F:\QQ]$ embeddings
$\sigma:F\hookrightarrow\CC$, such that
\begin{align}
 d&\le D,\qquad \log|\disc F|\le H,\qquad R_{\bar\sigma}=R_\sigma,
 \label{eq:disc}\\
 |\sigma f(z)|&\le R_\sigma\quad(z\in P),\qquad
 \prod_\sigma R_\sigma\le |P|\ee^H\Norm\frI,\label{eq:volume}\\
 &\forall z\in P\quad\exists m_z\in\NN,\quad
 1\le m_z\le\ee^H,\quad m_z f(z)\in\frI.\label{eq:den}
\end{align}
Here $\Norm\frI$ is the absolute ideal norm extended to fractional
ideals, and $\bar\sigma(a)=\overline{\sigma(a)}$. The product counts
both embeddings of a complex pair. The clearing integer may vary
with the point.
\end{definition}
\cert{Problem 89, \loc{Geometry}{161--195}.}

We work with
\[
 \eps=10^{-14},\qquad \delta=\eps/2,\qquad
 \Adm(P,t):\Longleftrightarrow
 |P|\ge2,\quad t\le\eps W(|P|),\quad\BX(P;\ee^t,t^3).
\]
Notice the two exponentials in the volume allowance $\exp(\ee^t)$.
The distinction between $t$ and the box parameter $H=\ee^t$ will
matter in passing to subsets.

\begin{lemma}[Restriction and balancing]\label{lem:balance}
Suppose $\BX(U;H,D)$ and $V\subseteq U$ with $|U|\le\ee^a|V|$,
$a\ge0$. Then $\BX(V;H+a,D)$. In particular, let $A,B$ be a
balanced pair and suppose $Q\subseteq A$, $R\subseteq B$ satisfy
$|Q|,|R|\ge\rho |A|$ and $\BX(Q\cup R;H,D)$, where
$0<\rho\le1$. We can make their sizes equal without falling below
$\rho |A|$ and use $H+a$ for any $a\ge\log(1/\rho)$.
\end{lemma}
\begin{proof}
Keep all data in Definition~\ref{def:box}. The only potential loss is
in \eqref{eq:volume}, and $|U|\ee^H\le |V|\ee^{H+a}$ pays for it.
For the second assertion keep $\min(|Q|,|R|)$ points of each
colour. Their union has size at least $\rho |A\cup B|\ge\rho|Q\cup R|$.
\end{proof}
\cert{\loc{ReboxTrim}{18--64}.}

Here are the three estimates used in the reduction. They have
different types of uniformity. The first holds eventually in $N$.
The other two hold eventually in the real variable $t$, uniformly
over all pairs meeting the displayed conditions.

\begin{prop}[First box]\label{prop:first}
For sufficiently large $N$, if $A,B$ are balanced and
$\Cst(A,B)\le N/1024$, there are $Q\subseteq A$, $R\subseteq B$
with
\[
 |Q|\ge |A|/160,\quad |R|\ge |B|/160,\qquad
 \BX\bigl(Q\cup R;\exp((\delta/2)W(N)),100W(N)^2\bigr).
\]
\end{prop}

\begin{prop}[Improvement]\label{prop:improve}
For all sufficiently large $t$, assume $\Adm(P,t)$, balance, and
$\Cst(A,B)\le N/2$. There are $Q\subseteq A$, $R\subseteq B$
such that
\[
 |Q|=|R|\ge (1-t^{-4})|A|,\qquad
 \BX\bigl(Q\cup R;\exp(t/2),(t/2)^3\bigr).
\]
\end{prop}

\begin{prop}[Terminal count]\label{prop:terminal}
For all sufficiently large $t$, a balanced pair satisfying $\Adm(P,t)$
obeys
\[
                   \Cst(A,B)\ge\exp(-114t)N.
\]
\end{prop}
\cert{The three interfaces are \Lean{Begin}, \Lean{Improve}, and \Lean{Finish}
in \loc{PairIteration}{19--36}.}

\begin{lemma}[Uniform descent]\label{lem:descent}
Propositions~\ref{prop:first}--\ref{prop:terminal} imply that there
is an absolute $c>0$ such that every sufficiently large balanced
pair satisfies $\Cst(A,B)>cN$.
\end{lemma}
\begin{proof}
Choose $T\ge2$ beyond both thresholds in the last two propositions.
Set
\[
 p=\exp(-228T),\qquad c=p/2048,\qquad t_0=\delta W(N),\qquad
 s=|A|/160 .
\]
For $N$ sufficiently large we have $t_0\ge T$,
$100W(N)^2\le t_0^3$ and
\[
                 \exp(t_0/2)+160\le\exp(t_0).
\]
Also, uniformly for $N/320\le M\le N$,
\begin{equation}\label{eq:dense}
 M\ge2,\qquad W(N)\le 2W(M).
\end{equation}
Indeed $L(M)\ge L(N)-\log 320$, and the ratio of the two iterated
logarithms tends uniformly to one.

Suppose $\Cst(A,B)\le cN$. Proposition~\ref{prop:first} and
Lemma~\ref{lem:balance} with $a=160$ give equally large subsets of
size at least $s$ each, in a box of parameters $\ee^{t_0},t_0^3$.
At scale $t$ we maintain, for the two current sets $U,V$,
\begin{equation}\label{eq:invariant}
 T\le t\le t_0,\quad |U|=|V|\ge s(1-t^{-4}),\quad
                 \BX(U\cup V;\ee^t,t^3).
\end{equation}
This holds at $t_0$. It implies $M=|U\cup V|\ge N/320$, since
$t^{-4}\le1/2$. Thus \eqref{eq:dense} gives $t\le\eps W(M)$.
By \eqref{eq:mono},
\[
 \Cst(U,V)\le cN\le N/2048\le M/2.
\]
We have recovered both hypotheses needed to continue at the current
population. If $t>2T$, apply Proposition~\ref{prop:improve}.
The new size per colour is at least
\[
 s(1-t^{-4})^2\ge s(1-16t^{-4})=s\bigl(1-(t/2)^{-4}\bigr).
\]
This proves \eqref{eq:invariant} at $t/2$. In particular no
unbounded product of unspecified retention factors is needed.

After finitely many halvings we reach $u\in[T,2T]$. Writing
$U,V$ for the final pair, Proposition~\ref{prop:terminal} gives
\[
 cN\ge\Cst(A,B)\ge\Cst(U,V)
 \ge \exp(-114u)|U\cup V|\ge pN/320,
\]
a contradiction.
\end{proof}
\cert{\loc{PairIteration}{38--161} and problem 89, \loc{Lattice}{20--105}.}

\section{Comparisons and the arithmetic model}\label{sec:comp}
A segment is an ordered pair of distinct points. Write $d(s)=y-x$
and $\ell(s)=|d(s)|$ for $s=(x,y)$, and put
\[
 \Omega=(A\times B)\cup(B\times A).
\]
A comparison is an ordered pair $(s,s')$ of segments of equal
length. It determines a unique direct isometry carrying the endpoints
of $s$ to the respective endpoints of $s'$, and a unique indirect one.
Indeed, the multiplier of the direct isometry is $d(s')/d(s)$,
and that of the indirect one is $d(s')/\overline{d(s)}$.

\subsection{Two counting conventions}
For $U\subset\Omega$ let $j$ be an auxiliary label, taking at most
$k$ values on each length class. Define
\[
 E_j(U)=|\{(s,s')\in U^2:\ell(s)=\ell(s'),\ j(s)=j(s')\}|.
\]
If $u_{r,i}$ denotes the multiplicity of $(r,i)$, then
\begin{equation}\label{eq:cs}
 |U|^2=\Big(\sum_{r,i}u_{r,i}\Big)^2
      \le \Del(A,B) k\sum_{r,i}u_{r,i}^2
      =\Del(A,B) k E_j(U).
\end{equation}
This also holds if we count only $A\times B$. In applying an upper
bound to $E_j(U)$ we can drop restrictions, provided every comparison
originally counted remains included. In particular, the factor
$\Del(A,B)$ in \eqref{eq:cs} is fixed \emph{before} such an enlargement.
When a set $P$ is known to admit a balanced colouring with
$256\Cst(A,B)\le N$, the formalization sometimes chooses a witness
afresh. Statements about the resulting uncoloured set $P$ survive
that choice. When extracting two colours or estimating their
rectangle we always specify the colouring being used.

Here is a useful device for the two possible colour assignments
of a motion. Write $m_{XY}(r)$ for the number of ordered pairs in
$X\times Y$ at distance at most $r$, including the diagonal.
\begin{lemma}\label{lem:near}
For finite sets in a metric space and $r\ge0$,
\[
 m_{XY}(r)\le m_{XX}(2r)+m_{YY}(2r),\qquad
 m_{X\cup Y,X\cup Y}(r)\le3\big(m_{XX}(2r)+m_{YY}(2r)\big).
\]
\end{lemma}
\begin{proof}
Charge all pairs with first endpoint $x$ to the first term if
$|Y\cap B(x,r)|\le|X\cap B(x,2r)|$, using closed balls. For a fixed
$y$ having any remaining neighbour $x$, all its remaining neighbours
lie in $X\cap B(x,2r)$. This set has fewer points than $Y\cap B(x,r)$,
which is contained in $Y\cap B(y,2r)$. Summing by $y$ proves the
first bound. Sum over the four choices of sides for the second.
\end{proof}
\cert{\loc{MatchNear}{37--89} and \loc{MatchShort}{37--48}.}

For example, if a motion interchanges two specified sets of
endpoints, its admissible domain is a union of two sets. The lemma
reduces a near-pair count on this union to counts on single sets,
where the source and image restrictions are unambiguous. The diagonal
is charged to the number of points of the motion.

A second estimate concerns short comparisons. For $X,Y\subset P$ put
$Q_{XY}(r)=|\{(s,s'):\ s\in X^2,\ s'\in Y^2,\ 0<\ell(s)=\ell(s')\le r\}|$.
Use the patch cover of radius scale $2v$ of \cite{GB}, with $v>0$.
Each relevant segment is contained in a patch, and the sums of the
patch sizes on the two sides are at most $49|X|$ and $49|Y|$.
Let $a,b$ bound the two maximum patch sizes. The all-pairs
incidence estimate in \loc{Rich}{871--901} bounds the number of
comparisons between patches of sizes $u,w$ by
$16C L(N)(uw)^{3/2}$, where $C$ is absolute. Summing gives
\begin{equation}\label{eq:short}
 Q_{XY}(2v)\le16C L(N)\sqrt{ab}\,(49N)^2
                \le40000 C L(N)N^2\sqrt{ab}.
\end{equation}
The value $N$ in this upper bound can be the size of the whole
ambient set. The restrictions on which endpoints a motion may send
to each other remain in the smaller sets $X,Y$.
\cert{\loc{MatchShort}{111--151}, \loc{MatchEnergy}{1--160},
\loc{MatchLedger}{1--179} and \loc{MatchLow}{96--174}.}

\subsection{Forcing a whole colour from a section}
A set is \emph{over} a subfield $E\subset\CC$ if some similarity
maps it into $E$. Take $E$ invariant under conjugation. An $E$-linear
map $f:\CC\to\CC$ is called faithful on $P$ if, for differences
$a,b$ of points of $P$ with $b\ne0$,
\[
               f(a)b=f(b)a\quad\Longrightarrow\quad a/b\in E.
\]
Such maps exist. In the finite-dimensional $E$-span of $P$, for
each ratio outside $E$ avoid the proper linear subspace defined by
the indicated equality. It is proper because $a,b$ are independent
over $E$. There are finitely many constraints and $E$ is infinite.
Extend the map linearly to $\CC$. For a complex affine map $g$
write $S_g=\{x\in P:f(x)=g(x)\}$.

\begin{lemma}\label{lem:section}
If $|S_g\cap A|>2\Del(A,B)$, then $B\subset S_g$. If the pair is
balanced, $2\Del(A,B)<N/2$, and $P$ is not over $E$, then
$|S_g|\le4\Del(A,B)$.
\end{lemma}
\begin{proof}
Fix $z\in B$. Some three distinct $x,y,w\in S_g\cap A$ are
equidistant from $z$. Translate and divide by $y-x$ so that these
points have coordinates $0,1,r$, where $r=(w-x)/(y-x)\in E$
by faithfulness. They lie on a circle, so $r\notin\RR$. Its centre
$q=(z-x)/(y-x)$ solves
\[
 q+\bar q=1,\qquad q\bar r+\bar q r=r\bar r .
\]
The determinant is nonzero and all coefficients are in $E$.
Hence $q\in E$. Linearity gives $f(z)=f(x)+q(f(y)-f(x))=g(z)$.
This proves the first assertion. If the size bound fails, one
colour triggers the first assertion, and the entire other colour
triggers it in reverse. Thus $S_g=P$. Normalizing any two points
of $P$ to $0,1$ now places $P$ over $E$, a contradiction.
\end{proof}
\cert{\loc{ColorCore}{182--240} uses the weaker cap
$2\cdot256\Del(A,B)$. See also problem 89, \loc{Projection}{83--92}.}

\subsection{How the middle motions force a field}
Write $q=W(N)/100$ and $H=\exp(\exp(8q))$. A middle motion has
unit multiplier and between $H^2$ and $N/H^2$ points mapped back
into $P$. Let $E$ be the subfield generated by the multipliers of
middle motions coming from comparisons on $P$. It is stable under
conjugation since the inverse of each multiplier is its conjugate.

\begin{lemma}\label{lem:over}
For sufficiently large $N$, if $256\Cst(A,B)\le N$ and $A,B$
are balanced, then $P$ is over $E$.
\end{lemma}
\begin{proof}
Suppose otherwise and choose a faithful $f$ as above. For a segment
$s=(x,y)$ write $a_s=(f(y)-f(x))/(y-x)$. The unique complex
affine map taking $x,y$ to $f(x),f(y)$ is denoted by $g_s$.
Take $k=\lceil\ee^{20q}\rceil$. Call $s$ thin if $|S_{g_s}|<8k$.
By Lemma~\ref{lem:section} and the rich-pair estimate of
\loc{Support}{1620--1630} in problem 89, the number of nonthin
segments is at most
\[
                192N^2/k+4\Del Nk .
\]
Here $\sqrt{L(N)}=\ee^{50q}$, so both terms are $o(N^2)$.
Consequently the set $U$ of thin segments in $\Omega$ has size
at least $N^2/4$ eventually. By \eqref{eq:cs} there are at least
$N^4/(16\Del)\ge16\ee^{50q}N^3$ comparisons in $U^2$.

There are at most $\ee^{10q}N^3$ comparisons on $P$ outside
the middle range, by \Lean{Large.outside} in
\loc{Scale}{830--850}. Every remaining comparison $(s,s')$ has
$d(s')/d(s)\in E$. By $E$-linearity this implies $a_s=a_{s'}$.
Fix the two endpoints of $s$ and the first endpoint $x'$ of $s'$.
The second endpoint lies in the section of the map
$z\mapsto f(x')+a_s(z-x')$. Since $s'$ is thin, there are fewer
than $8k$ choices whenever the fibre is nonempty. Thus at most
$8kN^3$ comparisons remain. The sum of the two upper bounds is
less than $16\ee^{50q}N^3$ for large $q$, a contradiction.
\end{proof}
\cert{\loc{ColorField}{20--38, 232--280}. The formal argument
allows a finite family of forbidden fields and uses a larger
upper bound for the section size.}

The same count supplies comparisons on a smaller set $P'\subseteq P$
with $|P'|\ge3N/4$. Each colour still has at least $N/4$ points.
After discarding at most $\ee^{-16q}N^2$ exceptional segments,
there remain at least $N^2/16$ cross-segments. They give at least
$\ee^{50q}N^3$ comparisons. If the cost of a further forbidden
class of comparisons is at most $\ee^{26q}N^3$, then more than
$N^3$ permissible comparisons remain. This is the version of
\Lean{Supply.bi_rich} used in the degree estimate.

\subsection{The degree estimate}
\begin{inputthm}[Field model]\label{lem:degree}
For all sufficiently large $N$, a balanced pair with
$256\Cst(A,B)\le N$ has a common similarity into a conjugation-stable
number field of degree at most $100 W(N)^2$.
\end{inputthm}
\cert{\loc{ColorDegree}{428--716}, culminating in \Lean{bi_degree_bound}.
See \loc{ColorField}{232--280} for the field of motion multipliers.}

Lemma~\ref{lem:over} by itself gives no bound on the degree of
the field. We describe the entropy contradiction that supplies
the missing bound. Failure of the degree estimate gives a real coordinate
grid, by \Lean{BiRegime.real_grid}. The chart selection keeps more
than $3N^3/4$ comparisons. Removing large fibres leaves a sample
$\mathcal R$ with $|\mathcal R|>N^3/2$ and at most $\exp(1000q)N$
entries over each value of the left label of
\loc{SampleEntropy}{74--82}. Write $X,Y$ for the first points
of the two segments under the uniform law on this sample. Then
\[
 H(\mathcal R)\ge3\log N-q,\qquad I(X;Y)\le1001q.
\]
Here $H(\mathcal R)$ is Shannon entropy with natural logarithms,
and $I(X;Y)=H(X)+H(Y)-H(X,Y)$. The left label fixes this pair
of first points. Bounding the conditional entropy of the sample
given the label by $1000q+\log N$ gives the second estimate.
The separated grid has $g\ge\lceil W(N)^2\rceil$ groups of axes.
The real or complex chart gap gives a net gain $1/q$ per group.
The trial inequality, with its loss term bounded by $302q$, gives
\[
       10000q\le g/q\le302q+I(X;Y)+2\le1303q+2,
\]
which fails for large $q$. This last step uses both the sample
size and its fibre cap.
\cert{\loc{ColorDegree}{503--575, 628--700}, problem 89,
\loc{SampleEntropy}{789--844} and \loc{TrialBound}{687--713, 793--810}.}

The geometric input for the next counting argument also has to
be available with only the cross hypothesis. In the notation of
\loc{LastScale}{693--750} put $F_0=\Lean{fieldSpread}(N)$ and
$Z^{175}=\sqrt N$. The construction in \loc{ColorSpread}{149--175}
deletes at most $\exp(-W(N)/200)N$ points. A similarity places the
rest in the unit disk, with at most $NF_0r^{7/4}$ points in a ball
of radius $r\ge Z^{-100}$. The short-comparison estimate
\eqref{eq:short} and the motion counts then give the low-multiplicity
estimate on every subset of the remainder. Its bound is
$C_1(B_0+1)(1+\log F_0)N^3$ when the two motion frequencies are at
most $\sqrt N F_0^{50}$ and the line through the first segment
contains at most $B_0$ points of the subset for each comparison.
Here $C_1$ is absolute. This is the form used in listing the
possible valuations of a displacement.

\section{From cross-displacements to a common progression}\label{sec:first}
We use $\BiggB_a(x)=\exp(\exp(ax))$ for $a>0$. There is a
substantial difference between counting lengths and counting
vectors in $\CC$. A priori many points of a circle may occur as
vectors of the same length. We first bound this multiplicity on
almost all directed cross-edges.

\subsection{Counting possible displacement vectors}
Choose a model from Lemma~\ref{lem:degree}. Work in its image and
let $d=[F:\QQ]$, $w=W(N)$. For a nonzero displacement $z$ consider
the valuations $\operatorname{ord}_{\frp}(z)$ at finite primes of
$F$, together with the archimedean data
\[
                \big(\lfloor\log|\sigma z|\rfloor\big)_\sigma .
\]
Only finitely many finite primes are needed to distinguish
valuations of this finite set of displacements. For example take
the union of the supports of the principal fractional ideals of
their pairwise ratios. A prime of $F$ is classified by the
\emph{rational prime below it} in the next lemma.

\begin{inputthm}[Lists of local data]\label{lem:profiles}
Fix $0<\gamma\le0.001$. There are constants $a\ge1$ and $\eta>0$
such that for sufficiently large $N$ with a balanced colouring
satisfying $256\Cst\le N$ the following holds, using a witnessing
colouring. Take $d\le100w^3$. Divide the finite collection above
at $\exp(aw)$, putting equality on the small side. Put
\[
 M=\exp((a+1)w),\quad B_*=\exp(83(a+1)w),\quad h=\exp(2\gamma w).
\]
The following three restrictions hold simultaneously after deleting
at most $(\ee^{-0.0005w}+\ee^{-0.1w}+\ee^{-\eta w})N^2$ elements of
$\Omega$.
\begin{enumerate}
\item At a fixed length there are at most $\BiggB_{6\gamma}(w)$
joint valuation vectors on the large primes.
\item There are at most $M$ small primes. Each small coordinate
takes at most $B_*$ values, and the entire archimedean vector takes
at most $B_*^d$ values.
\item There is a single vector on the small primes from which any
surviving valuation vector differs in at most $h$ coordinates.
\end{enumerate}
\end{inputthm}
\cert{\loc{PairPlaces}{173--217}, \loc{PairOrders}{242--254},
\loc{ColorLists}{71--100}, \loc{ReboxUniform}{316--329} and
\loc{PairDoubling}{53--95}.}

Here the first restriction is per length. In passing from comparisons
to a list one chooses reference segments within each length class
of the retained edges. The second restriction follows by making
the exclusions for individual coordinates simultaneously, using
\loc{ColorLevels}{92--125}. The third is a statement about most
segments in the whole set. Its exceptions may be intersected
with $\Omega$. The saving in the third restriction is essential.
Using all $M$ coordinates independently in the second restriction
would give a logarithmic cost of order $M\log B_*$, too large for
the next step.

\begin{lemma}\label{lem:vectors}
For any $b>0$, under the smallness hypothesis of
Lemma~\ref{lem:profiles}, one can retain a set $D\subset\Omega$
with $|\Omega\setminus D|=o(N^2)$ such that, for
$S=\{y-x:(x,y)\in D\}$, one has
\[
                     64|S|^3\le N^3\BiggB_b(w).
\]
\end{lemma}
\begin{proof}
Take $\gamma=\min(0.001,b/7)$. For each $k\le\lfloor h\rfloor$
there are at most $M^k B_*^k$ choices for the exceptional positions
and their values. For fixed finite and archimedean data choose
one reference displacement $z_0$. Each $z/z_0$ is a unit of
$\OO_F$ with $|\sigma(z/z_0)|\le\ee$ for every $\sigma$. There
are at most $(2\ee+1)^d$ possibilities. Indeed the difference of
two distinct such algebraic integers has absolute norm at least
one, so in some embedding their images differ by at least one.
In $\RR^{r_1}\times\CC^{r_2}$ with the maximum of the absolute
values, the open balls of radius $1/2$ centred at these points
are disjoint and contained in a ball of radius $\ee+1/2$.
The real dimension is $r_1+2r_2=d$.

Consequently each length contributes at most
\[
 V_*=\BiggB_{6\gamma}(w)(\lfloor h\rfloor+1)
           (M B_*)^{\lfloor h\rfloor} B_*^d (2\ee+1)^d
\]
vectors. We have
$\log V_*\le\exp(6\gamma w)+O_a(w\exp(2\gamma w)+w^4)$.
As $6\gamma<b$, we obtain $64 V_*^3\le\BiggB_b(w)$ eventually.
Now use $|S|\le\Del V_*$ and $\Del\le N$. Similarities multiply all
displacements by the same nonzero factor, preserving their count.
\end{proof}
\cert{Problem 89, \loc{LevelLists}{804--856}, \loc{SmallControl}{1164--1188}
and \loc{FirstDoubling}{128--150}. See \loc{PairDoubling}{32--52}.}

\subsection{Two applications of common neighbours}
The following purely additive step also works in an arbitrary
abelian group. The edges of $D$ need not occur in reverse pairs.
\begin{lemma}\label{lem:common}
Let $P=A\sqcup B$ be balanced and $D\subseteq\Omega$. With $S$
as above there is $V\subseteq P$ such that
\begin{equation}\label{eq:common}
 N|P\setminus V|\le64|\Omega\setminus D|,\qquad
              N^2|V-V|\le64|S|^3 .
\end{equation}
\end{lemma}
\begin{proof}
Write $s=|S|$, $r=|\Omega\setminus D|$. If $N^2\le64r$ take
$V=\varnothing$. Otherwise delete every vertex missing more than
$N/8$ outgoing edges. The remaining set $V$ satisfies
$N|P\setminus V|\le8r$ and $|P\setminus V|\le N/8$.

Let $J$ be the set of all differences of two vertices of $V$ of
the same colour. For each $\xi\in J$ fix one representation
$\xi=x-y$. At least $N/2-2(N/8)=N/4$ opposite vertices $z$
are common out-neighbours in $D$. The ordered pair
$(z-x,z-y)\in S^2$ recovers $\xi$ by subtraction and then $z$ by
the fixed representation. Hence
\[
                              N|J|\le4s^2.
\]
For each $\xi\in V-V$ fix a representation $x-y$ again. If the
colours agree, at least $N/8$ of the common neighbours just used
are in $V$. If the colours differ, take any out-neighbour of $x$
in $V$. There are at least $N/2-N/8-N/8=N/4$ choices, all of the
colour of $y$. In either case at least $N/8$ pairs
$(z-x,z-y)$ lie in $S\times(S\cup J)$ and again determine the
difference and the choice of $z$. Thus $N|V-V|\le8s(s+|J|)$.
A surviving vertex has at least $N/4$ different displacements.
Using $N\le4s$ gives
\[
 N^2|V-V|\le8Ns^2+32s^3\le64s^3 .
\]
\end{proof}
\cert{\loc{CrossDoubling}{28--248}, in particular \Lean{cross_neighbor_subset}.}

Lemmas~\ref{lem:vectors} and \ref{lem:common} imply that for every
fixed $b>0$ and sufficiently large $N$ there is $V\subset P$ with
\begin{equation}\label{eq:difference}
            |P\setminus V|\le N/4,\qquad
            |V-V|\le N\BiggB_b(W(N)).
\end{equation}
Both conclusions are independent of the colouring used to obtain
the list of displacements. We return now to the given $A,B$.

\subsection{Recovering a common coordinate system}
A logarithmic doubling bound $k$ means $|P-P|\le\ee^k|P|$.
A progression chart consists of a proper progression $U$ with
steps $\beta_i$ and integer side parameters $M_i$, a set of offsets
$\Lambda\subset P$, and expressions
\begin{equation}\label{eq:chart}
       z=\lambda(z)+\sum_{i=1}^r c_i(z)\beta_i,\qquad
 \lambda(z)\in\Lambda,\quad c_i(z)\in\ZZ,\quad |c_i(z)|\le 2M_i .
\end{equation}
In the chart used here $U\subseteq4P-4P$, with $4P$ the fourfold
sumset. Properness means that the progression parameters give
distinct points. We record the quantitative input for the sieve.

\begin{inputthm}[Preparation]\label{lem:prep}
Fix $b>1000$, put $\rho=10^{-5}/b$, and use
$b_0=\min(\rho/1000,10^{-4})$ in \eqref{eq:difference}.
If $\Cst(A,B)\le N/1024$, for large $N$ there are equally large
subsets of the original colours with total size $m\ge N/4$, and
a simultaneous similarity, with the following properties.
Write $P_*$ for the transformed union, $A_*,B_*$ for its two
parts, $X=W(m)/b$, and $Y=\exp(10^{-5}X)$.
\begin{enumerate}
\item $256\Cst(A_*,B_*)\le m$. The points are algebraic integers
in a nonreal conjugation-stable field $F$ of degree
$d\le\min(Y,100W(m)^2)$, and all their conjugates have modulus
at most $\exp(\exp Y)$.
\item There is a chart \eqref{eq:chart} with $r,k\le Y$,
$|\Lambda|\le\ee^Y$, and $\ee^{-Y}m\le|U|\le\ee^Y m$.
\item For some index $o$ one has $M_o\ge\BiggB_{10}(X)$.
The ratios $\beta_i/\beta_o$ with $M_i\ge\BiggB_{0.4}(X)$ generate
$F$ over $\QQ$.
\end{enumerate}
\end{inputthm}
\cert{\loc{CrossHeight}{23--73}, \loc{CrossScene}{29--45, 100--164}.
The chart and the quantitative data are in problem 89,
\loc{FirstDoubling}{428--446} and \loc{WideField}{29--39, 89--94}.}

Here is how one keeps the two colours through height recovery.
Normalize the score by $s=256\Cst(A,B)/N$. Restricting to a
balanced subset of at least half the union at most doubles $s$.
After losing $N/4$ points in \eqref{eq:difference}, either colour
still has at least $N/4$ points. Equalize them and form the first
chart on this set. This gives the first doubling of $s$.

For the second restriction, let the current total size be $m'$.
In the chart a shift of offsets is recoverable if it is zero or
is determined by two middle comparisons with the same chart code
and distinct multipliers. The two equations then have nonzero
difference of multipliers as the coefficient to be divided out.
The exceptional-edge bound in \loc{CrossHeightRecovery}{159--197}
leaves at most $(m')^2/8$ directed cross-edges on which recovery
fails. For each orientation separately, at least half the rectangle
therefore remains. Some $x$ of the first colour recovers the
shifts to at least half the second colour, and some $y$ of the
second colour does the reverse. The two selected sets can be made
equal in size, keeping $x$ in the first set if necessary by an
exchange. The zero shift is available for $x$ itself.

There is no need for $x$ and $y$ to recover each other at this
stage. Adjoin $\lambda(y)-\lambda(x)$ as one extra parameter.
Then every recovered offset is expressible relative to
$\lambda(x)$, since
\[
 \lambda(z)-\lambda(x)
   =(\lambda(z)-\lambda(y))+(\lambda(y)-\lambda(x)).
\]
The bounded-coefficient linear model and the height estimate
now apply to both sets together. This costs the second doubling,
so $s\le1$ and $m\ge N/4$. The field is chosen minimal for the
common model. A real model would put the points on a line, where
distances from one fixed point of the first colour already give
at least $m/4$ values. The remaining rank, height and generation
claims are the progression estimates in the preparation lemma.
\cert{\loc{CrossHeightCore}{92--103, 138--181},
\loc{CrossHeightRecovery}{116--221}, \loc{CrossHeightChart}{49--136}
and \loc{CrossHeightModel}{1--161}.}

The two centres in this argument are used only for coordinate
recovery. Extracting the actual arithmetic box will require two
\emph{adjacent} centres for a different graph.

\section{Converting comparisons into a box}\label{sec:links}
We next give the argument common to the first box and to the
improvement step. In this section $P=A\sqcup B$ again denotes the
\emph{current} set and $N=|P|$. The threshold in $X$ below is
independent of $P$. This uniformity allows the same argument to be
used at every scale.

\subsection{The input at scale \texorpdfstring{$X$}{X}}
For a set $D\subseteq P^2$ let $D(U,V)=|D\cap(U\times V)|$.
Use the following two rectangle bounds for all $U,V\subseteq P$,
with a fixed density parameter $\omega>0$:
\begin{align}
 \mathrm{Up}(C,\xi)\quad &D(U,V)\le
 \omega\big(C|U||V|+\xi N(|U|+|V|)\big),\label{eq:upper}\\
 \mathrm{Lo}(c_0,\xi)\quad &D(U,V)\ge
 \omega\big(c_0|U||V|-\xi N(|U|+|V|)\big).\label{eq:lower}
\end{align}
Put $\tau=\exp(-\exp(0.27X))$ and $K=\exp(0.11X)$. The two
upper bounds required are
\begin{equation}\label{eq:two-upper}
       \mathrm{Up}(C,\tau^2),\qquad
       \mathrm{Up}(\ee^K,\exp(-\exp(20X))).
\end{equation}
The second permits a much larger leading constant in exchange
for a smaller additive error.

\begin{definition}\label{def:input}
By comparison data at scale $X$ we mean a field $G$, a number
$\omega>0$, sets $E\subseteq D\subseteq P^2$ and a set $\cS$ of
equal-length comparisons on $P$, with the following properties.
\begin{enumerate}
\item $N>\BiggB_9(X)$, $N\ge2$, $\Cst(A,B)\le N$, and
$\omega\sqrt{L(N)}\ge\ee^{0.4X}$. There is a chart as in
part 2 of Lemma~\ref{lem:prep} with parameter at most $K$.
Both bounds in \eqref{eq:two-upper} hold.
\item $G$ is conjugation-stable with $[G:\QQ]\le\ee^{0.001X}$.
Every multiplier $u=d(s')/d(s)$ from $\cS$ has a positive integer
$m\le\exp(\exp(2X))$ such that $mu\in\OO_G$ and
$|\sigma(mu)|\le\exp(\exp(2X))$ for all $\sigma$.
The number of distinct joint valuation vectors of these $u$
at primes over rational primes $\le\BiggB_{0.012}(X)$, plus one,
is at most $\BiggB_{0.11}(X)$.
\item Every $U\subseteq E\cap(A\times B)$ satisfies
\begin{equation}\label{eq:control}
 |U|^2\le \Del(A,B)\ee^{0.04X}
 \big(|\cS\cap U^2|+\omega\ee^{0.22X}N^3\big).
\end{equation}
\end{enumerate}
\end{definition}
\cert{\loc{ReboxControl}{33--99}, problem 89, \loc{RotationBox}{33--42},
\loc{SignificantSet}{1000--1011} and \loc{WideField}{493--496}.}

The set $D$ need not consist of cross-pairs. Its rectangle
estimates have to hold even on thin subsets chosen after $D$ is
fixed. The universal quantifier in \eqref{eq:control} will allow
us to take $U$ to be precisely the surviving pairs that fail a
geometric test.

\subsection{Grouping and the cost of missing links}
\begin{inputthm}[Projection and volume]\label{lem:group}
For fixed $C>0$ and large $X$, comparison data give a stable
subfield $F\subseteq G$ and a directed graph of links
$\mathcal L\subseteq P^2$ with the following properties. Write
$\mathcal H=P^2\setminus\mathcal L$.
\begin{enumerate}
\item Each source has a label $i$. All vertices with label $i$
have the same allowable targets $T_i$, where
$\sum_i|T_i|\le\ee^K N$ over labels in use.
\item For $U=E\cap(A\times B)\cap\mathcal H$,
\begin{equation}\label{eq:combined}
 |\cS\cap U^2|+\omega\ee^{0.22X}N^3\le\omega\ee^{0.24X}N^3 .
\end{equation}
\item If there is a link, there is a common $u\ne0$ such that
each link $(x,y)$ has $u(y-x)\in F$, with conjugate bounds
$R_\sigma$ and a positive clearing integer at most $\ee^{a}$ into
a fixed nonzero ideal $I$, where $a=\exp(5X)$. The radii are
positive and conjugation-paired. For $T=\exp(20X)$ and
$\rho\ge\exp(-K)$ the bounds include
\[
       \log|\disc F|\le T,\qquad
       \prod_\sigma R_\sigma\le\rho N\ee^T\Norm I,\qquad
       2a+1\le T .
\]
\end{enumerate}
\end{inputthm}
\cert{\loc{ReboxControl}{57--118}, \loc{CrossRayBox}{253--350}.
The ingredients from problem 89 are \Lean{build_setup},
\Lean{combined_cost}, \Lean{ray_volume} and \Lean{good_hold}.}

Here the projection is made from a restricted set of rotations.
One adjoins $1$ to the multipliers in $\cS$ whose motions map at
least $\exp(-\exp(4X))N$ points back to $P$. Relations among the
steps of the chart, with coefficients of controlled size, give a
quotient of the coordinate space over $F$. A label records the
offset and the projected coordinate of the point. A link requires
the long directions to lie on one line in this quotient and the
difference of the labels to satisfy the relation test. For a
prescribed offset difference the accepted projected difference is
unique. Summing the possible targets over labels gives part 1.
In part 2 comparisons on missing links are counted by their motions,
using both rectangle bounds. The argument of \Lean{combined_cost}
allows the first segment to be restricted to the holes in $D$.
In particular its upper bound applies to $\cS\cap U^2$.
The one-dimensional quotient for a link allows the same scalar
$u$ to be used for every accepted difference. The lattice volume
estimate for this direction gives part 3. This last uniformity is
needed even if the two parts of the original set are far apart.

Combining \eqref{eq:control} and \eqref{eq:combined} yields
\begin{align}
 |E\cap(A\times B)\cap\mathcal H|^2
 &\le \Del\,\omega\ee^{0.28X}N^3
 \le\omega^2\ee^{-0.12X}N^4,\nonumber\\
 |E\cap(A\times B)\cap\mathcal H|
 &\le\omega\ee^{-0.06X}N^2. \label{eq:holes}
\end{align}
The second inequality on the first line follows from
$\Del\ee^{0.4X}\le N\omega$. This is the only point at which
the distance count enters the passage from the comparison data to
coverage.

\subsection{From weighted counts to actual neighbours}
Write $R=A\times B$ and let $A_i$ be the set of vertices of $A$
of label $i$. Applying \eqref{eq:upper} to the disjoint rectangles
$A_i\times(B\cap T_i)$ gives
\begin{equation}\label{eq:linksupper}
 |D\cap R\cap\mathcal L|\le\omega\big(C|R\cap\mathcal L|
                   +\tau^2(1+\ee^K)N^2\big).
\end{equation}
There is a further estimate when $\mathrm{Lo}(c_0,\tau^2)$ holds:
\begin{equation}\label{eq:holeslower}
 \omega c_0|R\cap\mathcal H|
 \le 2|D\cap R\cap\mathcal H|+
       \omega\tau\big((C+1)\ee^K+5\big)N^2 .
\end{equation}
To see it, partition the labels according as their fibre in $P$
has size $\le\tau N$ or $>\tau N$. For the light labels use the
lower bound on the product of their combined source set in $A$
with $B$. Subtract the upper bound for links from these labels,
whose total area is at most $\tau N\sum_i|T_i|\le\tau\ee^K N^2$.
The two errors together with this area cost at most
$\omega\tau(C\ee^K+1+\ee^K+2)N^2$. For the heavy labels there
are at most $1/\tau$ rectangles $A_i\times(B\setminus T_i)$.
Use the lower bound on each separately. Their total error is at
most $2\omega\tau N^2$. Bounding each of the two hole counts
by the full one proves \eqref{eq:holeslower}.
\cert{\loc{CrossGraphCoverage}{42--136}.}

Two consequences will be used. For fixed $c_0,C>0$ they hold
for all sufficiently large $X$.
\begin{enumerate}
\item If $|E\cap R|\ge c_0\omega N^2$, then by
\eqref{eq:holes} and \eqref{eq:linksupper},
\[
 |R\cap\mathcal L|\ge (c_0/2C) N^2\ge 2(c_0/C)|A||B|.
\]
Here $\ee^{-0.06X}+\tau^2(1+\ee^K)\le c_0/2$ and
$4|A||B|\le N^2$.
\item Suppose $A,B$ are balanced,
$\mathrm{Lo}(c_0,\tau^2)$ holds and $|D\setminus E|\le
\omega\ee^{-0.04X}N^2$. Then by \eqref{eq:holes},
\[
 |D\cap R\cap\mathcal H|\le\omega(\ee^{-0.04X}+\ee^{-0.06X})N^2.
\]
In \eqref{eq:holeslower} the total coefficient after division by
$\omega N^2$ is eventually at most $(c_0/8)\ee^{-0.03X}$,
since $\tau\ee^K=\exp(-\ee^{0.27X}+\ee^{0.11X})$.
Consequently $|R\cap\mathcal H|\le\tfrac12\ee^{-0.03X}|A||B|$.
\end{enumerate}

\begin{lemma}[Adjacent centres]\label{lem:stars}
Let $\Gamma\subseteq A\times B$ with $|A|=m>0$, $|B|=n>0$.
If $\rho>0$ and $2\rho mn\le(1+\rho)|\Gamma|$, there is an edge
$(x,y)\in\Gamma$ with $\deg(x)\ge\rho n$ and $\deg(y)\ge\rho m$.
\end{lemma}
\begin{proof}
Sum $n/\deg(x)+m/\deg(y)$ over edges. The first sum is at most
$mn$ and the second at most $mn$. On some edge the sum is at
most $2mn/|\Gamma|\le1+1/\rho$. Each summand is at least one,
so each is at most $1/\rho$.
\end{proof}
\cert{\loc{CrossRayBox}{41--111}.}

Apply the lemma to $\Gamma=R\cap\mathcal L$. The first consequence
allows $\rho=c_0/C$. In the second take $\rho=1-\ee^{-0.03X}$,
using $2\rho/(1+\rho)\le(1+\rho)/2$. Both choices exceed
$\exp(-K)$ eventually. Put $Q=\{z:(z,y)\in\Gamma\}$ and
$R'=\{z:(x,z)\in\Gamma\}$. A single similarity works on
$Q\cup R'$:
\[
 f(z)=\frac{u(z-x)}2=
 \begin{cases}
 (u(y-x)-u(y-z))/2& z\in Q,\\
 (u(z-x)-0)/2& z\in R'.
 \end{cases}
\]
Both terms in each numerator satisfy the bounds of
Lemma~\ref{lem:group}, so the average difference satisfies the same
archimedean bounds. If $m_1,m_2$ clear the two terms, then
$2m_1m_2\le\exp(2a+1)\le\ee^T$ clears the result. Finally,
$|Q\cup R'|\ge\rho N$ pays for the volume bound in that lemma.
We have proved the following transfer.

\begin{prop}[Two forms of box extraction]\label{prop:transfer}
From the data in Definition~\ref{def:input} and either of the
two hypotheses following \eqref{eq:holeslower}, one obtains
subsets of $A,B$ of relative sizes at least $c_0/C$ in the first
case and $1-\ee^{-0.03X}$ in the second. Their union lies in
a box with $H=\ee^{20X}$ over a stable subfield of $G$.
\end{prop}
\cert{\loc{CrossRayBox}{154--350}, \loc{ReboxControl}{119--151}.}

\section{Obtaining the first box}\label{sec:sieves}
Use the prepared set of Lemma~\ref{lem:prep}, temporarily writing
$N$ for its size $m$ and $F$ for its field. Thus $W(N)=bX$ with
$b>1000$ fixed. Write
\[
 \zeta_a(X)=\exp(-\exp(aX)),\qquad \mathcal R=A\times B .
\]
The goal is to meet Definition~\ref{def:input} with $C=2$ and
$|E\cap\mathcal R|\ge\omega N^2/20$. There are two different
constructions according to the size of $\log|\disc F|$.

\subsection{Local tests and a comparison code}
Complex conjugation on $F$ acts on prime ideals by
$\frp\mapsto\frp^*$. Let $p(\frp)$ be the rational prime below
$\frp$ and $q_{\frp}=\Norm\frp$. A prime has degree one when
$q_{\frp}=p(\frp)$. For $u=d(s')/d(s)$ from a comparison we have
$u\bar u=1$, and therefore
\begin{equation}\label{eq:mirror}
   \operatorname{ord}_{\frp^*}u=-\operatorname{ord}_{\frp}u .
\end{equation}
In particular a fixed prime of this involution cannot contribute
a nonzero order. We keep exceptional primes, including primes of
the discriminant and the support of the distinguished progression
axis with their conjugates, in a separate record. At level $Z$ the
record also includes all primes with $\log p(\frp)\le Z$.
The full exceptional set is defined in \loc{CrossReadMask}{301--311}.
At a prime outside the record, a mark on a segment records equality
of the two residue labels at that prime.

\begin{inputthm}[Initial screening]\label{lem:screen}
For fixed $b>1000$ and large $X$ one can use $D\subseteq P^2$,
$E\subseteq D\cap\mathcal R$, a label $j$ on $E$ refining length
and a set $S_0$ of equal-length comparisons as follows.
\begin{enumerate}
\item $\omega\ge\ee^{-bX}$, $\omega\sqrt{L(N)}\ge\ee^{0.4X}$,
\eqref{eq:two-upper} holds with $C=2$, and $|E|\ge\omega N^2/20$.
\item The number of labels is at most $\Del\ee^{0.04X}$ and
at most $\omega\ee^{0.2X}N^3$ ordered equal-label comparisons on $E$
are outside $S_0$.
\item $S_0$ has at most $\BiggB_{1.1}(X)$ distinct multipliers.
Deleting from it those comparisons failing the height condition
in Definition~\ref{def:input} costs at most $\zeta_1(X)N^3$.
The remaining multipliers meet the joint valuation bound in
that definition.
\end{enumerate}
\end{inputthm}
\cert{\loc{CrossNormCost}{305--322, 425--555, 924--1003, 1066--1115},
\loc{CrossPassingDensity}{602--658, 1245--1276} and
\loc{CrossBandInduction}{692--812, 935--1050, 1095--1128}.}

We give the construction and the accounting of this lemma.
The local moment estimates and the algebraic height estimates
used in it are proved in the modules indicated below. The common
height step starts by discarding segments with excessive valuation
changes relative to the progression axes, extreme local sizes or
a failure of the residue estimates. The exact tests are
\Lean{Clean} and \Lean{Safe} in \loc{CrossReadMask}{522--538} and
\loc{CrossPrimeFew}{269--280}. On clean segments the initial
valuation records of rotations are bounded by the two displacement
records. Proposition~\ref{prop:transfer} needs the much smaller
bound $\BiggB_{0.11}(X)$ for these initial data, even though the
full list of rotations may have size $\BiggB_{1.1}(X)$.
The two counts are separate in \Lean{initial_information} and
\Lean{height_discard}.

\casehead{Large discriminant}
Suppose $\log|\disc F|\ge\ee^{0.8X}$. Use $D=P^2$ and $\omega=1$.
In addition to the safety tests, bound the number of marks on
degree-one primes outside the level $\ee^{0.1X}$ record up to
$p(\frp)\le N\zeta_{0.078}(X)$, as in
\loc{CrossPrimeFew}{681--705, 892--896}. The number of failures
among \emph{all} off-diagonal segments is at most $N^2/5$
by \Lean{unsound_cost}. Restricting the good ones to $\mathcal R$
gives $|E|\ge(1/4-1/5)N^2=N^2/20$. Label by length alone.

Retain comparisons whose direct motions have at least
$\BiggB_{0.09}(X)$ matches on $P$, and for which the sum of
$\log q_{\frp}$ over the indicated primes of negative multiplier
order is at most $\ee^X$. The incidence estimate for the smaller
motions costs at most $\ee^{0.10X}N^3$. The bound for motions above
the order budget uses the large discriminant. In the notation of
\Lean{costly_weight}, the sum over the distinct inverse multipliers
of the reciprocal norms contributed by the tail of their profiles
is at most $\zeta_{0.4}(X)$. Counting possible sources for each such
profile costs at most $\zeta_{0.3}(X)N^3$ comparisons in total
by \Lean{costly_count}. Hence the omitted comparisons number at most
\[
               (\ee^{0.10X}+\zeta_{0.3}(X))N^3
                     \le\ee^{0.2X}N^3.
\]
The list bound for the remaining rotations is \Lean{outer_list}.
The height step described above finishes this case.
\cert{\loc{CrossNormCost}{506--532, 702--722, 834--866, 1204--1323, 1371--1387}.}

\casehead{Small discriminant}
Suppose $\log|\disc F|\le\ee^{0.8X}$. Among the degree-one primes
outside the level $\ee^X$ record take those with
$\log p(\frp)\le\ee^{(b-0.002)X}$ and $\frp^*\ne\frp$.
They are a union of conjugate pairs. Select exactly one member of
each pair and write $I$ for the selection. Set
\[
 v(I)=\sum_{\frp\in I} q_{\frp}^{-1},\qquad
 \omega=\ee^{-v(I)},\qquad
 D=\{s\in P^2:\ s\text{ has no mark at any }\frp\in I\}.
\]
Taking one side halves $v$ exactly. The prime-mass estimate in
\loc{CrossPassingDensity}{162--194, 305--368} gives
$\omega\ge\ee^{-bX/2}$ and $\omega\sqrt{L(N)}\ge\ee^{0.4X}$.

The rectangle estimate in \Lean{pass_estimate} is
\begin{equation}\label{eq:pass}
 \bigl|D(U,V)-\omega\,|U|\,|V|\bigr|\le
 \zeta_{0.35}(X)N^2+\zeta_{0.00007}(X)|U||V|.
\end{equation}
This discrepancy is estimated by truncated
inclusion--exclusion. For a test set $J$ the counted event is
simultaneous equality of the residue labels modulo all primes of
$J$, with main density $\prod_{\frp\in J}q_{\frp}^{-1}$.
The truncation is made on collections for which both the cardinality
and the product of norms are controlled. Their aggregate errors
are summed before specializing the two sets $U,V$.
In particular, independence of the actual congruences is not an
assumption.
\cert{\loc{CrossUnionTests}{508--531, 682--695},
\loc{CrossSampleEstimate}{630--655, 859--891} and
\loc{CrossPassingDensity}{436--462}.}

For the first bound in \eqref{eq:two-upper}, if one side has
size at most $\omega\tau^2 N$, the trivial product bound suffices.
Otherwise $\omega\tau^2 N(|U|+|V|)$ absorbs the first error of
\eqref{eq:pass}, since $\zeta_{0.35}(X)\le\omega^2\tau^4$ for
large $X$. The second error is absorbed by the factor $2$.
The finer upper bound follows from $\omega\ee^K\ge1$.
Specializing \eqref{eq:pass} to the balanced rectangle gives
\[
                         |D\cap\mathcal R|\ge0.1875\,\omega N^2 .
\]
One can choose the side $I$ and safe cross-segments so that,
at each fixed length, their orders agree at the remaining outer
primes with $p(\frp)>N\zeta_{0.078}(X)$. The cost of this choice
inside $D\cap\mathcal R$ is at most $0.01\,\omega N^2$. This is
the averaging argument over choices of representatives in
\Lean{chosen_side}. It uses a reference segment for each relevant
cross-length, hence does not ask for few lengths on $P^2$.

Consider the intervening range $J$ of degree-one primes outside
the record with
\[
    \ee^{(b-0.002)X}<\log p(\frp),\qquad
    p(\frp)\le N\zeta_{0.078}(X).
\]
Write $M(s)$ for the marked primes there. The precise bound needed
for this range is
\begin{equation}\label{eq:tally}
              \sum_{s\in D}|M(s)|\le0.0024X\,\omega N^2 .
\end{equation}
For the part below $\ee^{bX}-\ee^{(b-0.001)X}$ in logarithmic
prime size, the mixed moment bound gives
$(0.002X+14)\omega N^2$. For the remaining part one uses bands
with endpoints $\ee^{bX}-\ee^{aX}$, changing $a$ by $0.0003$.
The estimates \Lean{end_tally} and \Lean{band_tally} give a bound
$2\omega N^2$ for each of the terminal pieces. The number of
bands depends on $b$ alone. Their constant is absorbed by
$0.0004X$ for sufficiently large $X$, giving \eqref{eq:tally}.
\cert{\loc{CrossBandInduction}{373--414, 503--534, 586--616, 672--717}.}

Delete the segments with $|M(s)|>0.02X$. By \eqref{eq:tally}
this costs at most $0.12\,\omega N^2$. We are left with
\[
 |E|\ge(0.1875-0.01-0.12)\omega N^2
       =0.0575\,\omega N^2\ge\omega N^2/20 .
\]
Use $j(s)=(\ell(s),M(s))$. For a retained reference $s_0$ of
the same length the order identity for squared lengths and the
cleanliness tests imply
\[
 M(s)\subseteq M(s_0)\cup M(s_0)^*.
\]
Indeed a mark gives positive order relative to the local reference
axis. Equality of the two sums of conjugate orders forces a mark
on one of the two conjugate primes for the other segment.
There are at most $2^{0.04X}\le\ee^{0.04X}$ choices at this length.
For equal labels, the chosen half of the small tests, the common
large-prime orders and the intermediate marks give nonnegative
multiplier orders outside the record. Applying this also at the
conjugate prime and using \eqref{eq:mirror} shows the orders are
zero there. Thus \Lean{fixed_list} gives the bound on the full
rotation list. Here one can use \emph{all} equal-label comparisons
for $S_0$, so the loss before the height step is zero.
\cert{\loc{CrossBandInduction}{876--945, 996--1050} and
\loc{CrossNormCost}{533--555}.}

\subsection{Completing the first extraction}
\begin{proof}[Proof of Proposition~\ref{prop:first}]
Use the set $\cS$ from Lemma~\ref{lem:screen} after the height
deletion. For every $U\subseteq E$ the equal-label comparison
count is at most
\[
 |\cS\cap U^2|+
       (\omega\ee^{0.2X}+\zeta_1(X))N^3
 \le|\cS\cap U^2|+\omega\ee^{0.22X}N^3 ,
\]
since $\omega\ge\ee^{-bX}$. Equation~\eqref{eq:cs} proves
\eqref{eq:control}. The size, degree and chart bounds follow from
Lemma~\ref{lem:prep}, since $W(N)=bX$ and $b>1000$.
Proposition~\ref{prop:transfer} with $c_0=1/20$ and $C=2$
now gives a fraction $1/40$ of each prepared colour.

Return to $N$ for the original population and $m$ for the prepared
one. Take $b=20/(\delta/2)$ in Lemma~\ref{lem:prep}. Since
$N/4\le m\le N$ and the preparation is balanced, the net fraction
in each colour is at least $1/160$. The field of the box has
degree at most $100W(m)^2\le100W(N)^2$ and
\[
                  20X=(20/b)W(m)\le(\delta/2)W(N).
\]
Pulling back by the preparation similarity proves the claim.
\end{proof}
\cert{\loc{CrossFirstBridge}{49--112}, \loc{CrossFirstBox}{23--53}
and \loc{PairConclusion}{13--33}.}

\section{Counting in a normalized box}\label{sec:term}
We prove Proposition~\ref{prop:terminal} before the improvement
step because a consequence of the same count supplies primes for
that step. Write $L=L(N)$ and $W=W(N)$.

\subsection{Normalization}
Consider a balanced pair with $\Adm(P,t)$ and $\Cst(A,B)\le N$.
The inequality $t\le10^{-14}W$ implies $L\ge\exp(10^{14}t)$.
For sufficiently large $t$ the box can be normalized by a single
similarity so that its points lie in the same field $F$ and, for
$H_0=\exp(2t)$, satisfy
\begin{equation}\label{eq:room}
 \begin{gathered}
 d=[F:\QQ]\le t^3,\qquad \log|\disc F|\le H_0,\\
 |\sigma z|\le\exp(H_0+L/d),\quad
 1\le m_z\le\exp H_0,\quad m_z z\in\OO_F .
 \end{gathered}
\end{equation}
Here the $m_z$ are integers. We use the fractional-ideal balancing
lemma proved in \loc{PrimeAbundance}{630--707}. It selects a common
multiplier taking the fractional ideal into $\OO_F$ and compensating
for the different embedding radii. In the volume estimate the
factor $\Norm\frI$ cancels against the norm of the inverse ideal.
The discriminant and dimension costs are absorbed by
$\exp(\exp(2t))$. The resulting field is nonreal. If all points
were on a line, any fixed point of $B$ would have at most two
points of $A$ at each distance, giving $N\le4\Del$. This contradicts
$\Cst\le N$ for $\sqrt L\ge5$.
\cert{\loc{ReboxNormalize}{21--83}, \loc{ReboxSetup}{22--80} and
problem 89, \loc{PrimeAbundance}{709--718}.}

The count below only needs the relaxed version of \eqref{eq:room}
with $H=\ee^{3t}$ in place of $H_0$, and $L\ge\exp(10^{12}t)$.
This difference allows restriction to a dense subset later.
Use the parameters
\begin{equation}\label{eq:tscales}
 X=\ee^{10t},\quad Y=\ee^{100t},\quad Z=\ee^{111t},\quad
 B_0=\ee^{115t},\quad \lambda=L/10^6 .
\end{equation}
These letters are local to this section. Define
\[
  \mathcal P=\{\frp:Y<\log q_{\frp}\le\lambda,\ \frp^*\ne\frp\}.
\]
Choose a half $I$ of $\mathcal P$, one member of each conjugate
pair, and put $\omega=\exp(-\sum_{\frp\in I}1/q_{\frp})$.
A pair passes if its displacement is nonzero and has no positive
order at a prime of $I$. The test in the code allows the diagonal
when $I$ is empty. The subsequent removal of close pairs always
excludes it. Write $D$ for the set before this removal, including
that convention.

\subsection{The half sieve and the finite label}
For $s=(x,y)$ write $z_s=d(s)$ and
$w_s=m_xm_y z_s\in\OO_F$. The set $D'$ of cleaned pairs in $D$
imposes the two additional conditions
\begin{equation}\label{eq:cleanup}
 \min_\sigma|\sigma z_s|>\exp(H+L/d-X),\qquad
 \sum_{\log q_{\frp}\le Y}\operatorname{ord}_{\frp}(w_s)
                                 \log q_{\frp}\le Z .
\end{equation}
For $s\in D'$ use the label
\[
 j(s)=\left(\ell(s),
       \big(\max(0,\operatorname{ord}_{\frp}z_s)\big)_{
                                         \log q_{\frp}>\lambda}\right).
\]
The upper cutoff serves two purposes. It keeps the sieve within
its range of distribution and leaves a bounded number of prime
coordinates to record for a fixed length.

\begin{inputthm}[Estimates for a normalized box]\label{lem:sheet}
Uniformly in the relaxed setting of \eqref{eq:room} for large $t$
and for every choice of $I$, one has the following estimates.
\begin{enumerate}
\item $D$ satisfies $\mathrm{Up}(2,\ee^{-Y/3})$ and
$\mathrm{Lo}(1/2,\ee^{-Y/3})$, with
\begin{equation}\label{eq:density}
       \omega\sqrt L\ge\exp\big(\tfrac12\log Y-7\big),\qquad
       |D\setminus D'|\le\omega N^2\exp(-X/5).
\end{equation}
\item For each length there are at most $S=(2000001)^{4000000}$
distinct labels on $D'$. Among all equal-label comparisons on $D'$
there are at most $R_*$ distinct direct multipliers, where
\begin{align*}
 h_F(Z)&=(24+16\log(Z+1))d,\\
 R_*&=\exp(2Z+2h_F(Z)+4H)
                  (2(X+5)+1)^d(2\ee+1)^d .
\end{align*}
\item For any collection $\mathcal M$ of comparisons on $P$
whose first segment passes, with at most $R$ multipliers, one has
\begin{equation}\label{eq:passcount}
 |\mathcal M|\le\omega N^3\big(\ee^{18-B_0/2}R+C_*\big),
 \qquad C_*=\ee^{16}(1+B_0/Y)\,8C(1+B_0),
\end{equation}
where $C$ is the absolute incidence constant.
\end{enumerate}
\end{inputthm}
\cert{Problem 89, \loc{SheetSieve}{908--923, 1135--1142},
\loc{TerminalCleanup}{548--580, 913--1066, 1422--1438} and
\loc{PrimeAbundance}{95--99, 167--186}.}

We explain the estimates that govern the powers of $N$ here.
For the rectangle bound one first separates points according to
their denominator. On each pair of denominator classes a residue
test is a linear congruence between two integral coordinates.
The error is summed over denominator classes in the sheet sieve.
For the density, $2\sum_{\frp\in I}q_{\frp}^{-1}$ equals the
corresponding sum on $\mathcal P$. The interval estimate bounds
this by $\log L-\log Y+14$, giving \eqref{eq:density}. This
factor of two is the source of the square root of the logarithm.

For the label count, $\log|\Norm w_s|$ is at most
$L+d(3H+\log 2)\le2L$ by \eqref{eq:room}. Thus there are at most
$2000000$ prime factors counted with multiplicity above $\lambda$
on the logarithmic scale. For primes in this range no denominator
contributes. Indeed the norm of a denominator is at most $\ee^{dH}$,
and $dH<\lambda$. Fix one reference segment at the given length.
The identity $z_s\bar z_s=z_{s'}\bar z_{s'}$ puts all the relevant
prime factors in the union of its large-prime support and the
conjugate support. This gives at most $4000000$ positions, each
with values from $0$ to $2000000$, as claimed.

For a ratio of two equal-label segments, the orders at primes
above $\lambda$ cancel. In the middle interval both displacements
pass on $I$ and have no denominator primes there. Their orders
on $I$ are zero, hence the ratio also has order zero on $I^*$
by \eqref{eq:mirror}. At fixed primes use \eqref{eq:mirror}
directly. The remaining small-prime parts in \eqref{eq:cleanup}
are ideals of norm at most $\ee^Z$. Counting the two ideals and
the denominator products gives the exponential factor in $R_*$.
The embedding ratios lie in logarithmic intervals of width
controlled by $X$ by the first condition in \eqref{eq:cleanup}.
Partitioning into unit intervals and applying the packing argument
of Lemma~\ref{lem:vectors} gives the two remaining factors in $R_*$.
The motion estimate \eqref{eq:passcount} splits according to the
size of the domain matched by the motion, applying the thin-set
and dense-set estimates of \loc{SheetSieve}{1011--1077} before
summing. It is important that the factor $\omega$ appears also
in this upper bound.

\subsection{Restricting the lower bound to the cut}
\begin{lemma}\label{lem:terminalcut}
Under the hypotheses of Lemma~\ref{lem:sheet}, if $A,B\subseteq P$
are disjoint and $|A||B|\ge\ee^{-t}N^2$, then
\begin{equation}\label{eq:omegacount}
                         \omega N\le\ee^{163t}\Del(A,B).
\end{equation}
\end{lemma}
\begin{proof}
Put $u=\ee^{-t}$, and let $E=D'\cap(A\times B)$. Both
$\ee^{-Y/3}$ and $\ee^{-X/5}$ are at most $u/64$ for $t\ge100$.
Apply the rectangle lower bound and subtract the entire cleaning
cost, including any discarded segments outside the rectangle.
This gives
\begin{equation}\label{eq:terminaledges}
 |E|\ge \omega u N^2(1/2-2/64-1/64)\ge\omega u N^2/4 .
\end{equation}
The labels on $E$ number at most $S\Del(A,B)$. By \eqref{eq:cs}
we may bound the comparisons on $E$ by the number of equal-label
comparisons on all of $D'$. Since $d\le t^3$,
$\log R_*=O(\ee^{111t}+t^4)$, whence
$\ee^{18-B_0/2}R_*\le1$ eventually. It follows that
\[
 \frac{\omega^2u^2N^4}{16}
   \le |E|^2\le S\Del(A,B)\,\omega(1+C_*)N^3 .
\]
After cancellation,
$\omega N u^2\le16S(1+C_*)\Del(A,B)$.
Now $C_*=O(\ee^{130t})$ and $S$ is an absolute constant, so
$4S(1+C_*)\le\ee^{160t}$ for large $t$. Since $4\le\ee^t$,
this proves \eqref{eq:omegacount}.
\end{proof}
\cert{\loc{Terminal}{38--169} and problem 89,
\loc{PrimeAbundance}{321--334, 393--401}.}

\begin{proof}[Proof of Proposition~\ref{prop:terminal}]
If $\Cst(A,B)>N$, the result follows at once. Otherwise normalize
as in \eqref{eq:room}. Balance gives $|A||B|=N^2/4\ge\ee^{-t}N^2$.
Combining \eqref{eq:density} with Lemma~\ref{lem:terminalcut} gives
\[
 \ee^{49t}N\le\ee^{50t-7}N\le \omega\sqrt L\,N
                    \le\ee^{163t}\Cst(A,B).
\]
The similarity preserves the score. Dividing by $\ee^{163t}$
proves the asserted exponent $-114t$.
\end{proof}
\cert{\loc{PairFinish}{21--95}.}

There is also a consequence valid when $\Cst(A,B)\le N$.
Then $\omega\sqrt L\le\ee^{163t}$ by \eqref{eq:omegacount}, so
\begin{equation}\label{eq:abundance}
           \sum_{\frp\in\mathcal P}q_{\frp}^{-1}
                 =-2\log\omega\ge W-326t .
\end{equation}
Raising the lower logarithmic cutoff from $\ee^{100t}$ to
$\ee^{1000t}$ costs at most $900t+13$ in the interval estimate.
Thus the remaining mass is at least $W-1300t$ for large $t$.
This is the abundance estimate used in the next section.
\cert{\loc{ReboxAbundant}{22--59}.}

\section{Improving a box with summable loss}\label{sec:end}
At the first extraction a fixed fraction of each colour sufficed.
Repeating such a loss at every halving would give a constant tending
to zero with the original population. We use the normalized box to
retain almost all points instead.

\subsection{The field degree and two displacement lists}
We shall call the following the normalized hypotheses at $t$.
The pair is balanced, has $N\ge2$ and $\Cst(A,B)\le N$, and satisfies
\eqref{eq:room} with $H=\ee^{3t}$ in a nonreal stable field $F$
of degree $d\le t^3$, with $L(N)\ge\exp(10^{12}t)$.
The first normalization in Section~\ref{sec:term}, before relaxation,
also works on balanced subsets with at least half the population
and score at most their population, in the \emph{same} field.
Indeed $L$ decreases by at most $\log2$, and the difference between
$\ee^{3t}$ and $\ee^{2t}$ absorbs this change in the common radius.

\begin{inputthm}[Inner degree and displacement estimates]\label{lem:inner}
Under the normalized hypotheses, for all sufficiently large $t$,
\[
                              [F:\QQ]\le(t/2)^3 .
\]
For any fixed $\alpha>0$ there is $d_0>0$ such that for large $t$
and every half $I$ of $\mathcal P$ from Section~\ref{sec:term},
there is a subset $D_I$ of the passing pairs $P_I$ with
\begin{equation}\label{eq:edgelist}
 |P_I\setminus D_I|\le\ee^{-d_0t}\omega N^2,\qquad
 |\{d(s):s\in D_I\cap\Omega\}|\le\omega N\BiggB_\alpha(t).
\end{equation}
Both halves of $\mathcal P$ have the same density parameter.
\end{inputthm}
\cert{\loc{ReboxSetup}{123--139, 203--232},
\loc{ReboxInnerDegree}{413--457} and
\loc{ReboxDisplacementList}{697--731, 774--849}.}

We indicate the two distinct uses of the existing model. One
cannot simply apply Lemma~\ref{lem:degree} again. Its bound is
in terms of $W(N)$, which need not decrease appreciably when the
box is improved. Instead the coordinate trials are calibrated at
a parameter $q\le 2000000\,t$. With the auxiliary integer $n_1$
of that calibration, $W(n_1)=100q$. The comparison sample uses
middle motions whose first segment is separated in all embeddings.
If the degree were at least $16\lceil W(n_1)^2\rceil$, selection
of embedding orbits for conjugation gives a real, a circle, or a
complex chart. In each case the grid estimate rules out the sample.
The resulting bound is $O(t^2)$ and hence at most $(t/2)^3$ for
large $t$. This argument bounds the field already containing the
normalized box.
\cert{\loc{ReboxGridAllowance}{1--1345},
\loc{ReboxInnerDegree}{413--457}, in particular
\Lean{grid_degree} and \Lean{grid_size_bound}.}

For the second assertion, the terminal label already controls
large primes and the half tests control intermediate primes. For
the small primes the per-length list, after an exponentially small
relative deletion, has size at most $\BiggB_{\alpha/2}(t)$.
The list is obtained by separating the primes according to rational
prime size. On a selected residue domain a segment touches few
exceptional coordinates. At every untouched coordinate of a
reference segment the order of any segment of the same length
in the domain is fixed. On the exceptional coordinates use the
individual lists. This is the argument of
\loc{ReboxInnerDegree}{1262--1282, 1386--1440} and
\loc{ReboxDisplacementList}{441--470, 529--580}. Combining the
three ranges and packing the possible units bounds the number of
vectors on the retained cross-pairs by
\[
 \Del\,S\,\BiggB_{\alpha/2}(t)
      \big(2(\ee^{10t}+5)+1\big)^d(2\ee+1)^d .
\]
The factors after $\Del$ are at most $\BiggB_\alpha(t)$ eventually.
Moreover $\Del\le N/\sqrt L\le\omega N$ by \eqref{eq:density}.
This gives the density factor on the right of \eqref{eq:edgelist}.
Losing that factor would make the next common-neighbour estimate
ineffective when $\omega$ is small.

\subsection{Dense subsets with small difference set}
\begin{lemma}\label{lem:second-diff}
For each $b_1>0$ there exists $d_1>0$ such that, under the
normalized hypotheses and for large $t$, there is $V\subseteq P$
satisfying
\begin{equation}\label{eq:second}
           |P\setminus V|\le\ee^{-d_1t}N,\qquad
                   |V-V|\le N\BiggB_{b_1}(t).
\end{equation}
\end{lemma}
\begin{proof}
Choose $0<\alpha<b_1$ and set $J=\BiggB_\alpha(t)$.
Take the two sets $D_1,D_2$ in \eqref{eq:edgelist} for complementary
halves. Let $S_i$ be their displacement sets restricted to $\Omega$.
Write $\eta=\ee^{-d_0t}$ and enlarge the threshold in $t$ so that
$\ee^{-Y/3}\le\eta$ and $100000\eta\le1$.

We first work with ordered pairs $x,y\in A$. Call a pair rare if
there are fewer than $\omega^2N/4$ representations
\[
                y-x=v_1-v_2,\qquad v_i\in S_i .
\]
Let $\mathcal T$ be the set of rare pairs. Retain a target set
$U\subseteq B$ at whose vertices the incoming degree in each
passing graph is at most $64\omega N$. The total number of passing
pairs in each graph is at most $2\omega N^2$ by the total estimate
of the sheet sieve. At most $N/32$ points are deleted for each
of the two conditions, so $|U|\ge3N/8$.

For $(x,y)\in\mathcal T$ count $z\in U$ with $(x,z)$ passing the
first half and $(y,z)$ passing the second. The three-point estimate
\Lean{common_sum} of \loc{SheetSieve}{1188--1202} gives at least
\[
            \omega^2\big(0.95|\mathcal T|\,|U|-\eta N^3\big)
\]
triples in all. It applies to an arbitrary subset of endpoint
pairs, because the tests in the two legs are disjoint. If both
edges are retained, their displacements give a representation
of $y-x$. Distinct $z$ give distinct representations. Hence the
retained triples number at most $|\mathcal T|\omega^2N/4$.
A deleted edge has at most $64\omega N$ partners at its target.
Both deletions together cost at most $128\eta\omega^2N^3$. Therefore
\[
   (0.95\cdot3/8-1/4)|\mathcal T|\le129\eta N^2,\qquad
                         |\mathcal T|\le2000\eta N^2 .
\]
All other pairs have at most $4NJ^2$ different differences,
by dividing $|S_1||S_2|$ by $\omega^2N/4$.

Delete the points of $A$ with more than $N/8$ rare outgoing pairs.
This costs at most $16000\eta N$ points. For any two remaining
points at least $N/4$ points of $A$ are common nonrare targets.
The same injection as in Lemma~\ref{lem:common} gives, for the
remaining $A_0$,
\[
              |A_0-A_0|\le\frac{(4NJ^2)^2}{N/4}=64NJ^4.
\]
Interchanging the colours gives $B_0$ with the same bounds.

It remains to count mixed differences. Both sets have at least
$N/4$ points. The rectangle estimate for the first half, less
the deletions in \eqref{eq:edgelist}, gives a set
$D=D_1\cap(A_0\times B_0)$ with $|D|\ge\omega N^2/32$.
Here one may use the stronger retained sizes
$|A_0|,|B_0|\ge(1/2-16000\eta)N$ to absorb the errors.
For each $\xi\in B_0-A_0$ fix $b-a=\xi$.
Send $\xi$ and $(x,y)\in D$ to
\[
                       (b-y,\ y-x,\ x-a).
\]
Their sum recovers $\xi$, and the fixed representation then recovers
$x,y$. Consequently
\begin{equation}\label{eq:bridge}
 |B_0-A_0|\le
 \frac{(64NJ^4)^2\,\omega NJ}{\omega N^2/32}=131072NJ^9 .
\end{equation}
The opposite difference set has the same size. With $V=A_0\cup B_0$ we have
$|V-V|\le300000NJ^9$ and $|P\setminus V|\le100000\eta N$.
Since $\alpha<b_1$, $300000J^9\le\BiggB_{b_1}(t)$ for large $t$.
Taking, for instance, $d_1=d_0/2$ proves \eqref{eq:second}.
\end{proof}
\cert{\loc{ReboxNeighbors}{63--94, 319--392} and
\loc{ReboxExtract}{62--102, 128--255}.}

\subsection{Using the smaller scale}
We state the precise reapplication of the comparison estimate
needed after Lemma~\ref{lem:second-diff}.
\begin{inputthm}[New comparison data]\label{lem:second-data}
Suppose the normalized hypotheses hold at $t=10000x$ and $x$
is large. Assume a chart as in part 2 of Lemma~\ref{lem:prep}
with $Y=\ee^{0.00001x}$ and $[F:\QQ]\le Y$.
There are comparison data at $x$ in the same field, with
\[
 C=4,\qquad \mathrm{Lo}(1/4,\tau^2),\qquad
        |D\setminus E|\le\omega\ee^{-0.04x}N^2 ,
 \qquad \tau=\exp(-\exp(0.27x)).
\]
\end{inputthm}
\cert{\loc{ReboxIndexedChart}{434--443},
\loc{ReboxCommonModel}{644--672, 757--772, 803--822, 899--955},
\loc{ReboxLargeCase}{510--555, 780--836} and
\loc{ReboxSieveWeights}{289--331}.}

Here is the structure of the second sieve. Its first selection
is a half $I$ at the old cutoff $\exp(100t)$. For
$\log|\disc F|\ge\ee^{0.8x}$ the estimate \Lean{large_short}
applies to the safe part of this selection. One takes $D=P_I$
and $\omega=\exp(-v(I))$. In the other case use an additional
half $J$ of eligible conjugate pairs, outside the exceptional
places of the new chart, with
\[
 \ee^x<\log q_{\frp}\le\ee^{1000000x},\qquad
                v(J)\le (999999x+13)/2 .
\]
Here $1000000x=100t$, so the two sieve ranges are disjoint.
Use $D=P_I\cap P_J$ and density $\omega=\exp(-v(I)-v(J))$.
In particular the loss in log density from the second half is
bounded independently of $N$. Its contribution is compatible
with $\omega\sqrt L\ge\ee^{0.4x}$, since the first half has log
gain at least $50t-7$ in \eqref{eq:density}.

The joint rectangle estimate is needed even when one of the
sets is much smaller than $N$. An upper inclusion--exclusion
weight and the difference between the upper and lower weights
for $J$ are taken at truncation $\lceil\ee^{0.6x}\rceil$.
Estimate their means on $U\times V$, and then their sums
restricted by the $I$-tests. The upper weight bounds the joint
count from above. Subtracting the difference bounds it from below.
The resulting inequalities in \Lean{joint_estimate} are
\[
 \omega\big(\tfrac14 |U||V|-b_{UV}\big)\le D(U,V)
       \le\omega\big(4|U||V|+b_{UV}\big),\qquad
                b_{UV}=\tau^2 N(|U|+|V|).
\]
The stronger upper bound on very thin rectangles is obtained
by \Lean{fine_transfer} from the first sieve.
The test for the shortened rotation list bounds the exceptional
rotations by the sum of their return counts
\[
 r(u)=|\{z\in(P-P)\setminus\{0\}:uz\in P-P\}|,\qquad
               \sum_{u\ {\rm exceptional}}r(u)
                   \le\zeta_{0.15}(x)N .
\]
This permits the exclusion of comparisons even when a rotation
itself occurs often. The loss in the number of segments and the
cost in comparisons are separate estimates, \Lean{loss_transfer}
and \Lean{color_transfer}. The latter applies the terminal finite
label to the surviving cross-rectangle. For large $x$ the fixed
factor $S$ in that label fits within $\ee^{0.04x}$.

\begin{proof}[Proof of Proposition~\ref{prop:improve}]
Normalize the original pair as in \eqref{eq:room} and take
$b_1=10^{-11}$ in Lemma~\ref{lem:second-diff}. At worst all the
discarded points are in one colour. Intersect $V$ with each
colour and trim to equal sizes. The resulting $A',B'$ satisfy
\[
  |A'|=|B'|\ge (1-2\ee^{-d_1t})|A|,\qquad
  m=|A'\cup B'|\ge N/2 .
\]
This is where the assumption $\Cst(A,B)\le N/2$ is used.
It gives $\Cst(A',B')\le m$. The normalized hypotheses hold
on the smaller set. Its difference set is bounded by
$N\BiggB_{10^{-11}}(t)$ by inclusion.

With $x=t/10000$, the progression estimate \Lean{new_block} in
\loc{ReboxImprovement}{120--140} now gives the chart of
Lemma~\ref{lem:second-data}. Apply that lemma and the second case
of Proposition~\ref{prop:transfer}. We obtain subsets of $A',B'$
of relative sizes at least $1-\ee^{-0.03x}$ in a box of parameter
$\ee^{20x}$. Its field is a subfield of the original normalized
field, whose degree is at most $(t/2)^3$ by Lemma~\ref{lem:inner}
on the original pair. Trim the two colours to equality by
Lemma~\ref{lem:balance} with $a=1$. For large $t$,
\[
 \ee^{20x}+1\le\ee^{t/2},\qquad
 (1-2\ee^{-d_1t})(1-\ee^{-0.03x})
   \ge1-2\ee^{-d_1t}-\ee^{-0.000003t}\ge1-t^{-4}.
\]
Pulling back by the common similarity proves both required
bounds and the equality of sizes.
\end{proof}
\cert{\loc{ReboxImprovement}{71--216}, \loc{ReboxTrim}{31--64}.}

\clearpage
\section{Return to the Euclidean minimum}\label{sec:conclusion}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Apply Lemma~\ref{lem:descent} with the estimates proved in
Sections~\ref{sec:sieves}--\ref{sec:end}. For some fixed $c>0$,
every sufficiently large $n$ and all disjoint $n$-point sets
$A,B\subset\CC$ satisfy
\[
                 2cn<\Del(A,B)\sqrt{\log(4n)} .
\]
The real-linear isometry $(x,y)\mapsto x+iy$ preserves all distances,
the two cardinalities and disjointness. For $n\ge2$, $4n\le n^4$,
so $\sqrt{\log(4n)}\le2\sqrt{\log n}$. The asserted uniform
lower bound follows.

For completeness, the infimum in the formal problem is a minimum.
The two sets of $n$ consecutive points on a line with abscissas
$1,\ldots,n$ and $n+1,\ldots,2n$ exhibit a feasible cardinality.
Every nonempty subset of $\NN$ has a least element, so a pair
realizes $m(n)$. The lower bound applies to this pair as well.
If \eqref{eq:question} held, then for the fixed $c>0$ above,
$m(n)\le c n/\sqrt{\log n}$ eventually, a contradiction.
\end{proof}
\cert{\loc{Basic}{11--25, 83--113, 143--166},
\loc{PairIteration}{111--175}, \loc{PairConclusion}{20--40}
and the supplemental \Lean{checks/Planar.lean}.}

The conclusion is uniform in the two sets and requires no lattice
subset or general-position condition. The constant $c$ depends
on eventual thresholds in the arithmetic estimates. This argument
does not yield a useful numerical value for small configurations.
The use of balance is substantive in the estimates of common
neighbours, in the cross-rectangle area and in the control of losses.
No claim about a sharp bound for unequal cardinalities is made here.

\section{Formal proof and research record}\label{sec:formal}
\subsection{Statement and dependencies}
The formal target uses \Lean{EuclideanSpace} over $\RR$ indexed by
$\mathrm{Fin}\,2$, finite sets, the natural-number infimum and
the little-$o$ relation at the filter \Lean{atTop}. The frozen
entry in the supplement is the following Lean theorem, displayed
here by its full name.
\begin{center}
\Lean{Conjectures.Cuts.Refuteb23a1fe6dcde9a0dcd2734eb}
\end{center}
Its type is the literal negation of \eqref{eq:question}. The file
\Lean{checks/Frozen.lean} checks definitional equality with
$\neg\Lean{Cross661.Small}$ and applies the entry to the explicit
formula. The stronger, eventually uniform lower bound is obtained
in \Lean{PairIteration.lower_bound}. The file \Lean{checks/Planar.lean}
derives it in precisely the Euclidean form of Theorem~\ref{th:main}
as \Lean{Erdos89.planar_cross_lower_661}. This last file is an
additional local check outside the platform submission.

\begin{center}
\small
\begin{tabular}{@{}p{0.29\linewidth}p{0.63\linewidth}@{}}
\toprule
Mathematical step & Selected declarations in the supplement\\
\midrule
Field and differences & \Lean{bi_degree_bound}, \Lean{pair_doubling}\\
First box & \Lean{cross_first_box_fixed}, \Lean{pair_start}\\
Two-colour transfer & \Lean{cross_first_transfer}, \Lean{cross_improve_transfer}\\
Terminal count & \Lean{cross_terminal_count}, \Lean{pair_finish}\\
Loss and degree & \Lean{difference_set}, \Lean{inner_degree}\\
Improvement & \Lean{improve_normalized}, \Lean{cross_box_improvement}\\
Descent and negation & \Lean{PairIteration.lower_bound}, \Lean{refute_661}\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\subsection{How the hypotheses are discharged}
The iteration lemma is stated with three hypotheses so that the
numerical descent can be checked separately. In the namespace
\Lean{Erdos89.PairIteration}, \Lean{lower_bound} takes proofs of
\Lean{Begin}, \Lean{Improve} and \Lean{Finish}. They correspond to
Propositions~\ref{prop:first}, \ref{prop:improve} and
\ref{prop:terminal}. A proof that ended at this lemma would give
only a conditional result.

The crucial instantiation occurs in
\href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/8903271b625a0c6b0948152ea37248092a29ea9c/lean/Conjectures/Cuts/Refuteb23a1fe6dcde9a0dcd2734eb/PairConclusion.lean\#L20-L40}{\Lean{PairConclusion.lean}}.
Write $\varepsilon$ for the positive constant \Lean{exponent}
and set $\delta=\varepsilon/2$. The proof of \Lean{pair_start}
applies \Lean{cross_first_box_fixed} to the degree and doubling
estimates. It therefore supplies \Lean{Begin} at $\delta$.
After rewriting $2\delta=\varepsilon$, the theorems
\Lean{cross_box_improvement} and \Lean{pair_finish} supply the
other two proofs at the required scale. Each of these declarations
is proved in the imported modules.

There is one quantifier change to check. The descent gives
a constant $c>0$ before the configuration is chosen. With
$N=2n$, the conclusion and the witness that would follow from
\eqref{eq:question} have the respective forms
\[
\begin{aligned}
 &\text{for every sufficiently large }n,\quad
   \text{for all eligible } A,B,\quad &&\Cst(A,B)>2cn,\\
 &\text{for every sufficiently large }n,\quad
   \text{for some eligible } A,B,\quad &&\Cst(A,B)\le 2cn .
\end{aligned}
\]
Here eligible means disjoint sets of $n$ points each.
\Lean{Cross661.small_witness} uses the same $c$ in the second
line. The proof of \Lean{PairIteration.refute} chooses one $n$
above both thresholds and applies the first line to that witness.
Thus \Lean{Erdos89.refute_661} has type $\neg\Lean{Cross661.Small}$
with no remaining assumptions. The public entry applies it directly.

\subsection{Checks and limits of verification}
All 87 problem~661 modules, including the entry, and the 99
imported problem~89 modules~\cite{GB} compiled under Lean~4.36.0
with Mathlib revision \Lean{fc4f59e577fe}. A second build from
the exported sources used the same external dependencies and
no previously compiled project modules. The supplement records
the file hashes, import order, commands and logs for both builds.

On 30 December 2026 the Goldbach platform returned an accepted
verdict for the refutation of \Lean{L-erdos-p661}. In the local
build, Lean reports precisely \Lean{propext}, \Lean{Classical.choice}
and \Lean{Quot.sound} for both the frozen entry and the Euclidean
lower bound. The supplemental replay starts with Mathlib and no
project modules. It processes all 186 project modules in import
order. The recorded run covers 18,853 logical declaration entries,
including 13,850 theorem entries, with two repeated proofs checked
under fresh names. Eight compiler-generated recursion helpers
in the imported modules remain outside the logical environment.
No new axioms are introduced by the project.

\paragraph{The matching upper bound.}
The supplement \Lean{checks/SharpOrder.lean} adapts the unconditional
parts of Hasegawa's \Lean{SumTwoSquares.lean} and
\Lean{661.lean}~\cite{Hasegawa}. Let $b(k)$ indicate the positive
sums of two squares. A convolution estimate gives
$\sum_{1\le k\le X} b(k)/k\ll\sqrt{\log X}$. The inequality
$b(k)\log k\le 2(\Lambda*b)(k)$, with $\Lambda$ the von Mangoldt
function, then yields the counting bound used in
Corollary~\ref{cor:order}. The Lean proof needs only this upper
estimate from the Landau--Ramanujan theorem.

The planar minimum in the adapted proof agrees by definition with
\Lean{Cross661.minimum}.
\Lean{Cross661.grid_upper} gives the upper estimate and
\Lean{Cross661.sharp_order} proves the two-sided asymptotic order
for this same minimum. Both use only the three standard axioms
listed above. The platform verified the refutation. We checked
the planar lower bound and the two-sided result locally, including
a separate kernel replay of both supplements.
\cert{\loc{SharpOrder}{407--423, 489--539, 548--585, 628--644, 670--738, 745--796}.}

\clearpage
\subsection{Origin of the argument and use of AI}
An unpublished research note supplied at the start of the project,
dated 29 December 2026 and referred to here as
\emph{A reassessment of eight problems}, Section~1, suggested
examining a structured subset of one colour and using a sieve on
the two sets. The one-sided argument would first require a dense
lattice subset, for which the problem supplies no hypothesis.
For example, if three noncollinear lattice points have prescribed
squared distances to a centre, subtraction of the three circle
equations gives two linear equations for that centre. The
coefficients are integral. This observation makes denominator
estimates accessible in structured examples. It gives no way
to produce the lattice points in an arbitrary configuration.
In the present proof the first common structure comes from the
field of multipliers and the estimate for $V-V$ in
\eqref{eq:common}. The centres of Lemma~\ref{lem:stars} are
then chosen only after geometric and arithmetic restrictions
on their links have been proved. We acknowledge
Price's arithmetic method and its formal implementation
\cite{Price,PriceLean}, and the Goldbach port \cite{GB}.

This paper was generated with substantial AI assistance. The author
selected the problem and supplied the starting note. OpenAI models
operating through Codex assisted in developing the argument,
adapting and writing Lean code, checking estimates and compilation,
and drafting and editing the manuscript and supplement. The
supplement describes these roles, the checks completed and the
remaining limits of verification. AI-assisted cross-checks do
not constitute independent human peer review.

\subsection{How to read the formal supplement}
The 87 submitted modules contain 40,661 lines. They include
adaptations of earlier arguments as well as the new two-colour
steps. The 99 modules for problem 89 contain 131,117 lines.
The line counts include comments and blank lines. For the main
logical route start with \Lean{PairConclusion}, then follow
\Lean{PairIteration} and the three proofs of its hypotheses.
For the arithmetic estimates use the line references next to
the formal lemmas. The offline index in the archive allows lookup
by module, declaration and line number.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Source snapshot & Revision, abbreviated\\
\midrule
Formal target & \Lean{b95b16ced8e2}\\
Goldbach base & \Lean{10a59ef78288}\\
Problem 661, local proof commit & \Lean{827fc983b396}\\
Problem 661, public proof commit & \Lean{8903271b625a}\\
Lean compiler & \Lean{611c117bfaf7}\\
Mathlib & \Lean{fc4f59e577fe}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Availability.}
The \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/8903271b625a0c6b0948152ea37248092a29ea9c/lean/Conjectures/Cuts/Refuteb23a1fe6dcde9a0dcd2734eb.lean}{public Lean entry}
and its dependencies are available at the revision in
\cite{Public661}. The Git blob identifiers of all 186 project
modules match those in the supplement. The archive includes
the manuscript source, proof files, version pins, checking
programs and local build and replay logs.


\clearpage
\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{4pt}
\bibitem{Alcantara}
J. Alc\'antara.
\href{https://github.com/juanfran/erdos-661-bipartite-distances/blob/512dbbe1c547727a661596d1f6b40dc1c986622d/bipartite.pdf}{\emph{Bipartite distinct distances in the plane}}.
Preprint, December 2026.
\href{https://github.com/juanfran/erdos-661-bipartite-distances/blob/512dbbe1c547727a661596d1f6b40dc1c986622d/bipartite.tex\#L271-L333}{Sections 6--7},
revision \Lean{512dbbe1c547}.
\bibitem{BM}
B.~C. Berndt and P. Moree.
\emph{Sums of two squares and the tau-function: Ramanujan's trail}.
\href{https://arxiv.org/abs/2409.03428v3}{arXiv:2409.03428v3}, 2025.
\bibitem{ES}
G. Elekes and M. Sharir.
\href{https://arxiv.org/abs/1005.0982}{Incidences in three
dimensions and distinct distances in the plane}.
\emph{Combinatorics, Probability and Computing} \textbf{20} (2011),
571--608.
\bibitem{Erdos}
P. Erd\H os.
\href{https://www.renyi.hu/~p_erdos/1946-03.pdf}{On sets of
distances of $n$ points}.
\emph{American Mathematical Monthly} \textbf{53} (1946), 248--250.
\bibitem{FC}
Formal Conjectures contributors.
\href{https://github.com/google-deepmind/formal-conjectures/blob/b95b16ced8e2afdb809f0f4ce26f54d78ed680e5/FormalConjectures/ErdosProblems/661.lean}{Erd\H os problem 661}.
Formal Conjectures, revision \Lean{b95b16ced8e2}.
See also \href{https://github.com/google-deepmind/formal-conjectures/issues/861}{issue 861}.
\bibitem{GB}
Goldbach contributors.
\href{https://github.com/CGandGameEngineLearner/goldbach-proofs/tree/10a59ef78288615f536902d48c5e6bbf7b927b82/lean/Conjectures/Erdos/P89}{Lean 4.36 adaptation of the problem 89 development}.
\emph{goldbach-proofs}, revision \Lean{10a59ef78288}.
Problem registry, \href{https://www.goldbach.tech/problems/erdos}{Erd\H os problems}, entry \Lean{L-erdos-p661}.
\bibitem{Public661}
Goldbach contributors.
\href{https://github.com/CGandGameEngineLearner/goldbach-proofs/commit/8903271b625a0c6b0948152ea37248092a29ea9c}{Lean~4 refutation of the main statement of Erd\H os problem~661}.
\emph{goldbach-proofs}, public revision \Lean{8903271b625a},
30 December 2026.
\href{https://github.com/CGandGameEngineLearner/goldbach-proofs/tree/8903271b625a0c6b0948152ea37248092a29ea9c/lean/Conjectures/Cuts/Refuteb23a1fe6dcde9a0dcd2734eb}{Proof modules}.
\bibitem{GK}
L. Guth and N.~H. Katz.
\href{https://annals.math.princeton.edu/2015/181-1/p02}{On the
Erd\H os distinct distances problem in the plane}.
\emph{Annals of Mathematics} (2) \textbf{181} (2015), 155--190.
\bibitem{Hasegawa}
T. Hasegawa.
\href{https://github.com/KuhakuLabs/erdos-661/blob/4e6e6ecdc945a752f88923ff28960a6fc72b146c/paper/erdos661.pdf}{\emph{A lower bound for distinct distances between two planar point sets}}.
Preprint, December 2026.
\href{https://doi.org/10.5281/zenodo.25441735}{doi:10.5281/zenodo.25441735}.
See also
\href{https://github.com/KuhakuLabs/erdos-661/blob/4e6e6ecdc945a752f88923ff28960a6fc72b146c/lean4/HeightBridge.lean\#L130-L143}{\Lean{HeightBridge.lean}},
revision \Lean{4e6e6ecdc945}.
\bibitem{Mathialagan}
S. Mathialagan.
\emph{On bipartite distinct distances in the plane}.
\href{https://arxiv.org/abs/1912.01883}{arXiv:1912.01883}, 2019.
\bibitem{Price}
L. Price (contributor).
\emph{A proof of the planar Erd\H os distinct distances conjecture}.
\href{https://hexagonmath.org/2612.03581v1}{Hexagon 2612.03581v1},
18 December 2026. AI-generated preprint.
\bibitem{PriceLean}
L. Price and contributors.
\href{https://github.com/Leeham06972452/erdos-89/tree/f5db245c234921822d8802248827f43d5d5d87d5}{\emph{erdos-89}, Lean formalization for problem 89}.
Revision \Lean{f5db245c2349}. Apache License 2.0.
\end{thebibliography}
\end{document}